\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{graphicx,booktabs,array,longtable}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\usepackage{enumitem}
\usepackage{fancyhdr}
\usepackage{placeins}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\cost}{\operatorname{cost}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}

\setlist{nosep,leftmargin=*}
\hypersetup{pdftitle={Edge Search and Recovery after Certified Deletion: Sharp Bounds for a Shared Index},pdfauthor={Justin Candler},pdfsubject={Exact joint recovery bounds and a separation at identical local degrees}}
\title{\vspace{-1.4em}Edge Search and Recovery after Certified Deletion:\\[0.35em]\large Sharp Bounds for a Shared Index}
\author{\href{https://orcid.org/0009-0000-8579-5495}{\color{black}Justin Candler}\\\normalsize Nous Enterprises LLC}
\date{\small 13 December 2026\quad $\cdot$\quad Preprint v0.4.1\\[-1pt]\href{https://doi.org/10.5281/zenodo.25176827}{10.5281/zenodo.25176827}\quad $\cdot$\quad\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
An index for a two-element set may have to support two tasks: recovering both elements, or recovering the survivor after the identity of a deleted element is supplied. We study the worst-case number of singleton membership tests when the same $q$-valued index must support either task. The encoder partitions the edges of a complete graph into message classes. Recovery after certified deletion depends only on their vertex degrees; full recovery also depends on how their edges are arranged.

At $n=qd$, $q\ge2$ and $d\ge3$, any encoder $f$ with worst-case survivor cost $D(f)\le d-1$ obeys $T(g)+d\le 2T(f)+1$ for every competing encoder $g$, where $T$ is optimal worst-case full-recovery cost. The factor two is sharp even under identical labeled degree tables. For every power of two $q\ge2$, we construct two encoders on $4q^2$ vertices with equal class sizes and the same degree at every vertex in every class. Both attain the minimum worst-case and uniform mean survivor cost. Their optimal full-recovery costs are $2q^2+2q-1$ and $4q^2-2q$, respectively, a ratio tending to two. We also determine the complete adaptive trade-off for $1{,}024$ vertices and $16$ messages. Full recovery first becomes possible in $256$ tests, with optimal survivor cost $238$; the minimum survivor cost $63$ first becomes attainable at $543$ tests. Attainment is established by explicit finite certificates and checked by exhaustive decoding. Constructions near $n=qd$ and a conservation identity explain when inference after an all-negative transcript saves one further test. We also give a necessary and sufficient residual-set criterion for arbitrary finite graphs. The universal comparison, graph criterion and general matched-degree existence theorem have machine-checked proofs, with formal scope specified in the supplement.
\end{abstract}

\clearpage
\thispagestyle{plain}
\tableofcontents
\clearpage
\section{Introduction}\label{sec:introduction}
Suppose a readable archive has exactly two marked coordinates. An encoder observes the pair and writes a short auxiliary message. Later, a decoder receives one of two requests. It must either recover the original pair, or recover the remaining mark after a certified deletion supplies the identity of the removed coordinate. The message is fixed before the request is known. How well can one index support both tasks, and how much can two indexes differ when they leave exactly the same local candidate counts?

The distinction is visible even for the pair $\{17,901\}$. Full recovery must identify both coordinates. A certificate that $17$ was deleted supplies one endpoint and leaves a search for $901$. The certificate changes the information available to the decoder; the index written before the request remains the same. We count singleton membership tests of the readable support. The message, the deleted identity and public computation are free.\footnote{Here ``certified'' means that a supplied identity is guaranteed to have belonged to the original pair. It does not mean that the decoder constructs or checks a cryptographic certificate. Section~\ref{sec:extensions} treats the separate problem of testing an untrusted deletion claim.}

An encoder is equivalently an edge coloring of a complete graph. A message identifies a graph of possible pairs. Once the deleted vertex is known, its neighbors in that graph are exactly the possible survivors. A neighborhood of size $d$ requires $d-1$ singleton tests in the worst case: each negative answer rules out one candidate, and the last candidate can be inferred. Before deletion, the unknown edge may lie anywhere in the graph. The arrangement and overlap of neighborhoods then affect how efficiently an endpoint can be located. The design problem is to partition all pairs into graphs that meet a degree constraint and a search constraint simultaneously.

Our principal result bounds the extent of this distinction. Write $T(f)$ for optimal worst-case full-recovery cost and $D(f)$ for optimal worst-case survivor cost with encoder $f$. At $n=qd$, where $q\ge2$ and $d\ge3$, every encoder satisfying $D(f)\le d-1$ obeys
\[
 T(g)+d\le2T(f)+1
\]
for every competing encoder $g$ on the same vertex and message sets. The reference encoder must support efficient survivor recovery; the competing encoder need satisfy no degree constraint. The upper comparison follows from a capped version of the classical decision-tree capacity bound. Establishing its sharpness while preserving every local degree requires more structure.

For $1{,}024$ vertices and sixteen messages, consider two encoders in which every message class contains $32{,}736$ edges and every vertex has degree $63$ in one class and $64$ in each of the other fifteen. The deficient class is the same for that vertex in both encoders. Their entire labeled degree tables agree, yet their optimal full-recovery costs are $543$ and $992$ tests. Both attain worst-case survivor cost $63$ and the globally minimum uniform mean survivor cost, approximately $32.45357$. The comparison therefore holds after both local counts and the survivor objective have been fixed optimally.

We construct these encoders for an infinite family. For every power of two $q\ge2$, a block encoder and an affine encoder on $4q^2$ vertices have the same degree at every vertex in every message class. Their exact full costs are $2q^2+2q-1$ and $4q^2-2q$. The first is globally optimal under the common survivor cap, and the ratio of the second cost to the first approaches two. This proves that the leading constant in the universal inequality cannot be improved, even with identical labeled degrees and optimal survivor recovery. The additive inequality is also attained on this family if the competing encoder is unrestricted; that separate assertion does not impose matched degrees.

A second contribution determines the entire adaptive trade-off for the four-bit instance. Full recovery first becomes possible at $256$ tests, where the least possible survivor cost is $238$. The minimum survivor cost $63$ first becomes attainable at $543$ tests. Degree and decision-tree capacity inequalities give a lower bound at every integer budget. Explicit partitions attain it at the $124$ budgets where the bound changes; reusing those partitions covers all $288$ budgets from $256$ through $543$. The attainment argument is finite and certificate based. Exhaustive decoding checks the witnesses, while a separate internal implementation regenerates two further certificate series. Successful generation at these parameters makes no existence claim for arbitrary parameters.

A third contribution explains the role of inference at tight budgets. A decoder can finish after an all-negative transcript only when at most one edge remains possible. Summing this allowance over message classes gives a conservation identity. Near $n=qd$, that identity determines when removing one vertex can save one full-recovery test and when a saving is impossible. At $q=16$ and $d=64$, successive removals from $1{,}024$ through $1{,}019$ vertices permit one-test savings. The next removal does not: the proposed shorter schedule would require $21$ distinct inferable edges across sixteen classes, which can support at most sixteen. The resulting plateau is an exact combinatorial obstruction.

The paper also separates several changes to the query model. Validating an untrusted deletion claim, fixing a full-query list before answers arrive, and maintaining the same canonical message after a replacement impose different constraints. Their costs need not be attained by the same encoder. We state the resulting comparisons in the main text and provide their derivations in the appendices. These extensions clarify which savings come from supplied information, which come from adapting tests to answers, and which depend on permitting the retained message to be recomputed.

The evidence follows the same distinctions. General proofs establish the comparison, the constructions and the graph characterizations. Finite certificates establish particular partitions and their decoder costs. The formal supplement verifies specified mathematical statements and records the proof terms and checking history; it does not, by itself, certify every finite input file or establish an existence theorem for untested parameters. No experimental conclusion about a trained model or a deployed memory system is part of the present results.

\paragraph{Organization.}
Section~\ref{sec:prior} places the problem in the literature on edge search, auxiliary indexes and graph decompositions. Section~\ref{sec:model} defines the oracle and develops the scan and capacity characterizations. Section~\ref{sec:separation} proves the universal comparison and its sharpness. Section~\ref{sec:frontier} determines the finite four-bit frontier and explains how its witnesses are constructed and checked. Section~\ref{sec:population} studies changes in population size, and Section~\ref{sec:extensions} develops validation, fixed-query and update restrictions. Section~\ref{sec:discussion} states the limits and open questions. Appendices~\ref{app:cyclic-general}--\ref{app:original-witnesses} contain auxiliary constructions and proofs; Appendix~\ref{app:evidence} records evidence scope and reproduction details.

\section{Prior work and scope of the contribution}\label{sec:prior}

\subsection{Classical incidence search}
The fixed-graph problem underlying full recovery is the incidence-search problem of Aigner and Triesch~\cite{aigner1988}. An unknown edge is promised to belong to a known graph, and a query asks whether a specified vertex is an endpoint. Triesch's earlier account states this oracle, the sharp bound
\[
 |E(G)|\le 1+\frac{T(T+1)}2,
\]
and the computational difficulty of finding an optimal strategy~\cite[Satz~1--2]{triesch1986}. The negative-answer path provides the relevant counting argument: a first positive answer at the $i$th test leaves only $T-i$ further singleton tests, while a feasible all-negative transcript can identify one final edge. We use this classical argument with an additional maximum-degree constraint. The capped quantity $B(T,d)$ in Section~\ref{sec:model} makes that constraint explicit; the singleton oracle and uncapped triangular bound are established background.\footnote{The official archive dates Triesch's note as B15h (1986) and records its original printed appearance in 1987. It also identifies the 1988 paper with Aigner as the final publication. These versions are one research lineage.}

Gerzen studies incidence tests on sets of at most $p$ vertices~\cite{gerzen2008}. Our oracle is the special case $p=1$. Her Theorem~1.10 records the Aigner--Triesch bound, and Proposition~4.1 connects the all-negative strategy with the size of a set whose removal leaves one edge. In particular, the vertex-cover lower bound used in Appendix~\ref{app:small-degree} belongs to this existing framework. The residual-set criterion in Proposition~\ref{prop:growth} states the full search condition in a form suited to reverse constructions: a small residual graph must grow back to all vertices without violating any remaining query allowance. Its role is to expose a constructive certificate and to support the encoder proofs below. A characterization by an existential seed and all intermediate sets is not by itself an efficient algorithm for finding that seed.\footnote{The distinction is between verifying a supplied scan and optimizing over all scans. The first can be checked directly from the graph; the second retains the combinatorial search problem. Gerzen's broader $p$-test setting also makes clear why bounds for tests of larger sets require separate hypotheses.}

\subsection{A shared index couples the graph problems}
The optimization in this paper takes place one level above a single graph. An encoder assigns every two-element support to one of $q$ messages, so its message classes must partition $E(K_n)$. We choose that partition before learning whether the request will be full recovery or recovery after a true endpoint is supplied. The survivor task constrains every vertex degree of every class. Full recovery constrains the arrangement of those same edges through the negative-path scan. Satisfying either condition independently is insufficient: class sizes do not control local candidate sets, and local candidate-set sizes do not determine an optimal full-recovery tree.

This formulation explains the two different contributions of the main results. The universal comparison follows from capped capacity and the elementary upper bound of $n-1$ full tests. The matched-degree constructions show that its multiplicative constant remains sharp after all labeled local degrees, all class sizes, and optimal survivor recovery have been imposed simultaneously. The latter assertion requires complete partitions with exact search costs; an isolated pair of graphs with the same degrees would not establish it. The four-bit frontier answers a different existence question: for the fixed population and message budget, every numerically feasible point is attained by at least one certified partition. No claim that the capacity inequalities characterize every partition, or every parameter triple, is needed.

\subsection{Systematic indexing and the query oracle}
The separation between readable data and an auxiliary message is related to systematic data structures. G\'al and Miltersen study representations that preserve the original data and append an index, while charging probes rather than unrestricted computation~\cite{gal2007}. The shared-index model here fixes a much smaller input family---the incidence vectors of two-element sets---and reveals the entire message without charging its read cost. Its objectives also include a second task with supplied endpoint information. Their lower bounds for prefix sums and substring search therefore provide context for the accounting convention; they do not transfer as bounds for this recovery problem.

The term ``edge search'' also occurs for substantially different tests. In the model considered by Chen, a selected induced subgraph is tested for the presence of a defective edge~\cite{chen2011}. If the hidden edge lies in a star with a known center, choosing the center together with a subset of leaves tests that whole subset of candidates. Binary splitting then recovers one of $64$ leaves in six tests. With the singleton survivor oracle used here, a negative answer excludes only one leaf, and the worst-case cost is $63$. This example fixes the operational distinction before any bounds are compared. Our fixed-list results likewise use one prescribed set of individually tested vertices; their observations are the intersections of candidate edges with that set, not arbitrary pooled tests.

\subsection{Decomposition tools and scope of attribution}
Two construction ingredients have established combinatorial sources. The affine-plane structure used in the historical affine witness is recorded by Bal and DeBiasio~\cite[Definition~22 and Proposition~23]{bal2022}: parallel classes partition the edges of a complete graph into unions of disjoint cliques. That incidence structure supplies a useful organization of pairs. The pairing of directions, the assignment of the remaining edges, the matching of labeled degrees and the exact search orders require the arguments given here.\footnote{The cited numbering is from the published 2022 article. Its affine-plane proposition is the relevant input; the paper's size-Ramsey bounds are not used as search-complexity results.}

At degree cap two, Bryant's path-packing theorem supplies a partition into paths of prescribed balanced lengths~\cite{bryant2010}; the exact statement is reproduced in~\cite[Theorem~1.1]{javadi2016}. Walecki's Hamilton-cycle decomposition supplies the complementary odd-order case~\cite{alspach2008}. Appendix~\ref{app:small-degree} combines these decomposition results with the search cost of each component. A decomposition theorem ensures that all pairs are assigned once. The query-cost calculation remains a separate obligation.

The present article consolidates results developed in the author's preceding monograph and internal studies~\cite{candler043,candler010,candler020}. Those records supply provenance, rather than additional independent confirmation. The arguments needed for the main theorems are presented in the article. The appendices retain the auxiliary constructions, finite certificates, negative controls and the exact scope of the formal verification. The contribution is the stated joint recovery problem and its sharp constructions; neither a broad priority claim over all forms of graph search nor a claim about learned-model behavior is required.

\section{Model and capacity bounds}\label{sec:model}
This section specifies the information available to each decoder and reduces the two recovery tasks to conditions on the message-class graphs. The scan characterization describes an entire adaptive decision tree by its all-negative path and its first-positive branches. It yields both a numerical capacity bound and a structural certificate. The distinction matters: fitting the edge count within a capacity does not, by itself, construct a compatible partition of all pairs.

\subsection{Information, admissible queries and cost}
Let $V$ be a set of $n\ge2$ vertices, let $M=\binom n2$, and let
\[
 f:\binom V2\longrightarrow\{0,\ldots,q-1\}
\]
be a deterministic encoder, where $q$ is a positive integer. Budgets $T$ and $D$ are nonnegative integers. The hidden support is $X=\{u,v\}$. The decoder sees $f(X)$ and may test whether a named coordinate belongs to the current support. Full recovery probes $X$ and returns both endpoints. Certified deletion supplies a true $a\in X$ and allows probes of $X\setminus\{a\}$ to recover its sole member. The two tasks are alternatives, not consecutive stages of one decoding procedure. The encoder is chosen publicly before the hidden pair is selected and before the task is announced. Only its pair-specific message is retained as auxiliary information.\footnote{For $q=16$ the retained message has four bits. The full public description of the encoder, which can be much larger, is not charged to that message. Nor is the computation used to evaluate the encoder or form a decoder's candidate set. These conventions are essential to interpreting the finite certificates.}

A full-recovery query at vertex $v$ returns $1$ exactly when $v\in X$. A survivor query returns $1$ exactly when $v$ is the one remaining element after deletion. The task must be solved without error on every admissible input. Query choices may depend on the message and preceding answers, and survivor choices may also depend on the supplied deleted vertex. We minimize worst-case depth over such adaptive procedures.\footnote{The stated worst-case model is deterministic. Allowing random coins while retaining zero error and bounding the cost for every coin outcome cannot improve the optimum: fixing the coins gives a deterministic admissible decoder. Expected-cost or bounded-error randomized models are different questions.}

Write $T(f)$ and $D(f)$ for the least worst-case full and survivor costs achievable with a fixed encoder. At fixed $n,q$, define
\[
 D^*(T)=\min\{D(f):T(f)\le T\},
\]
with the feasible set understood to be empty when full recovery is impossible. The notation distinguishes optimizing a decoder for a fixed encoder, through $T(f)$ and $D(f)$, from optimizing the encoder itself, through $D^*(T)$. Mean-cost optimality will additionally specify its input distribution. Decoders may choose each test from the preceding answers. For message $c$, let $G_c$ have edge set $f^{-1}(c)$, and set $d=D+1$. Empty message classes are allowed and have cost zero; correctness requirements on their inputs are vacuous.

For a nonempty message class, knowing a deleted endpoint reduces the possible hidden edges to one star. Consequently the encoder's optimal survivor cost is $\max_c\Delta(G_c)-1$. Maximizing over messages and deleted endpoints is necessary because either can occur. An optimal full decoder may instead use a different decision tree for each message; its cost is the largest optimal depth among the classes.

\begin{samepage}
\subsection{Scans as complete recovery certificates}
The following form of the negative-path argument supplies a certificate for both tasks.

\begin{proposition}[Scan characterization]\label{prop:scan}
A graph $G$ admits full budget $T$ and survivor budget $D$ if and only if $\Delta(G)\le D+1$ and there is a list of distinct vertices $v_1,\ldots,v_s$, with $s\le T$, such that
\begin{enumerate}[label=(\roman*)]
\item at most $T+1-i$ edges have $v_i$ as their first endpoint in the list;
\item at most one edge has neither endpoint in the list.
\end{enumerate}
\end{proposition}
\end{samepage}
\begin{proof}
For a certified deletion of $a$, the possible survivors are the neighbors of $a$. A negative singleton test excludes at most one candidate. Testing all but one neighbor is sufficient, so the survivor condition is exactly the degree bound.

For full recovery, follow a decoder along its negative answers for as long as that transcript is feasible. Repeated tests can be removed. If the first hit is at position $i$, one endpoint is known and the remaining endpoint ranges over the edges first hit there. If there are $k$ such edges, an adversary can require $k-1$ additional singleton tests. Hence $i+k-1\le T$. A terminal all-negative transcript must identify at most one remaining edge.

Conversely, scan the list until a hit. Test the remaining possible partners, inferring the last candidate if needed. The cost on branch $i$ is at most $i+k-1\le T$. If all scan answers are negative, return the unique remaining edge whenever that branch is feasible.
\end{proof}

The first-hit convention prevents double counting. An edge met at rank $i$ belongs to the positive branch at that rank, even if its other endpoint occurs later in the scan. Earlier negative answers have already ruled out all edges incident to earlier scan vertices. A branch with $k$ surviving partners therefore uses $i$ tests to reach its first hit and at most $k-1$ more to identify the other endpoint. The condition $k\le T+1-i$ records the remaining query budget exactly.

\subsection{Counting capacity and unused positions}
Define the capped capacity
\begin{equation}\label{eq:capacity}
 B(T,d)=1+\sum_{i=1}^T\min(i,d).
\end{equation}
The final $1$ is the single edge that may be inferred after every scan answer is negative. The summands combine two restrictions on a first-hit branch: at most $d$ incident edges are available, and the remaining tests permit only a decreasing number of candidate partners. Reversing the rank order gives the increasing sequence in~\eqref{eq:capacity}.\footnote{An impossible all-negative transcript contributes no edge. The capacity still allows one because it is a universal upper bound. A zero-test class can contain one edge, which the decoder identifies from the message alone.}

Summing the first-hit capacities in Proposition~\ref{prop:scan} and, separately, summing degrees gives the necessary conditions
\begin{equation}\label{eq:bounds}
 M\le qB(T,d),\qquad M\le q\left\lfloor\frac{nd}{2}\right\rfloor.
\end{equation}
The floor is per message class. For example, $n=13$, $q=4$ and $d=3$ require $78$ edges to fit into at most $4\cdot19=76$ positions. Moving the floor outside the product would lose this obstruction. When $T\ge d-1$,
\begin{equation}\label{eq:linearcapacity}
 B(T,d)=1+dT-\frac{d(d-1)}2.
\end{equation}

There is also an exact accounting identity. Let $e_c\in\{0,1\}$ be the number of edges missed by the scan in class $c$, and let $E=\sum_c e_c$. Pad absent ranks with zero first-hit counts, and let $U$ be the total difference between the allowed and realized counts across all ranks and classes. Every edge is either first hit once or inferred after all negatives. Therefore
\begin{equation}\label{eq:conservation}
 E=M-q\{B(T,d)-1\}+U,\qquad 0\le E\le q.
\end{equation}
Here $U\ge0$ counts unused first-hit positions, rather than unidentified edges. Adding the realized first-hit counts gives $q(B(T,d)-1)-U$, and adding the residual edges gives $M$; rearrangement proves~\eqref{eq:conservation}. If $M=qB(T,d)$, every first-hit position is full and every class has one inferable edge. The identity will distinguish a numerical capacity bound from the structural conditions required to attain it.

\subsection{An equivalent residual-set criterion}
The scan certificate can also be read backwards. Start with the vertices left after all tests have returned negative, then restore tested vertices in reverse order. At each restoration the number of incident edges into the set already present must fit the available first-hit allowance. The following criterion expresses this condition without choosing an order in advance. It applies to a fixed finite graph, whether or not that graph belongs to an encoder partition.
\begin{proposition}[Residual-set growth criterion]\label{prop:growth}
Let $G$ be any finite simple graph with vertex set $V$ of size $n$. Its unknown edge is recoverable by at most $T$ singleton queries if and only if there exists $W\subseteq V$ such that $G[W]$ contains at most one edge, $|W|\ge n-T$, and for every $W\subseteq U\subsetneq V$ there exists $x\in V\setminus U$ with
\[
 \deg_U(x)\le T+|U|+1-n.
\]
Here $\deg_U(x)$ counts the neighbors of $x$ in $U$.
\end{proposition}
\begin{proof}
For necessity, take the vertices left after a valid negative-path scan as $W$. Given $U$, choose the last scanned vertex $x$ outside $U$, at scan position $i$. All $n-i$ vertices remaining after this test are in $U$. Of the neighbors of $x$ in $U$, at most $T+1-i$ remain untested and at most $|U|-(n-i)$ were tested earlier. Their sum is the required bound. Conversely, begin with $W$, and successively adjoin an eligible vertex until $V$ is reached. If $|W|=n-T+r$, the first allowance is $r+1$ and each addition raises it by one. Reverse the additions to obtain a scan satisfying Proposition~\ref{prop:scan}. The residual set has at most one edge, including the case of an empty message class.
\end{proof}

There is a useful interpretation of the growth rule in the complement graph. For $0\le T\le n-1$, put $r=n-T-1$ and let $\overline G$ denote the complement of $G$. Since $x\notin U$,
\[
 \deg_U^{\overline G}(x)=|U|-\deg_U^G(x),
\]
so the eligibility condition is exactly $\deg_U^{\overline G}(x)\ge r$. Starting from $W$, this is the usual $r$-neighbor bootstrap rule: add any vertex with at least $r$ neighbors already present~\cite[Section~1]{balogh2012bootstrap}. Monotonicity makes the final closure independent of the order of eligible additions. Thus the criterion asks for a percolating seed in $\overline G$ whose size is at least $r+1$ and whose induced graph in $G$ has at most one edge.\footnote{This is a deterministic reformulation of Proposition~\ref{prop:growth}. No randomly chosen seed or probabilistic percolation threshold is assumed, and the threshold results of~\cite{balogh2012bootstrap} are not invoked. The restriction on $G[W]$ is the search problem's additional terminal condition.}

\section{A universal comparison and its sharpness}\label{sec:separation}
At $n=qd$, efficient survivor recovery forces the reference encoder's maximum class degree close to the smallest possible value. The capacity bound then imposes a substantial full-recovery cost on that encoder. Comparing this lower bound with the elementary upper bound for any competing encoder gives a universal inequality. We first establish the inequality and then construct an infinite family showing that its leading constant remains sharp under the much stronger constraint of identical labeled degree tables.

\subsection{The universal inequality}
\begin{theorem}[Universal factor-two comparison]\label{thm:factor}
Let $n=qd$, with $q\ge2$ and $d\ge3$. For every encoder $f$ satisfying $D(f)\le d-1$ and every encoder $g$ on the same vertex and label sets,
\[
 T(g)+d\le 2T(f)+1,\qquad T(g)<2T(f).
\]
\end{theorem}
\begin{proof}
Write $t=T(f)$. The degree cap and~\eqref{eq:bounds} give $d(n-1)\le2B(t,d)$. If $t<d$, then $2B(t,d)\le2+d(d-1)$, whereas $d(n-1)\ge d(2d-1)$; this is impossible for $d\ge3$. Using~\eqref{eq:linearcapacity} gives
\[
 d(n+d-2-2t)\le2.
\]
The expression in parentheses is an integer, so $d\ge3$ implies $n+d\le2t+2$. Equivalently,
\begin{equation}\label{eq:capped-lower}
 T(f)\ge\left\lceil\frac{n+d-2}{2}\right\rceil.
\end{equation}
For any $g$,  querying $n-1$ vertices determines the remaining membership from the known support size two. Hence $T(g)\le n-1\le2t+1-d<2t$.
\end{proof}
The bound is valid without requiring the second encoder to meet the survivor constraint. We next show why even imposing identical local degrees cannot improve its limiting multiplicative constant.

The parameter conditions matter. The equality $n=qd$ ties the population to the available message classes and the survivor cap. The integrality step in the proof uses $d\ge3$; it is not an asymptotic approximation. The theorem compares optimal decoder costs for fixed encoders, and makes no assertion that every implementation achieves those costs.

\subsection{Identical labeled degrees and different full costs}
Let $x_{cv}$ denote the degree of vertex $v$ in message class $c$. Equality of the matrix $(x_{cv})$ fixes every worst-case survivor cost and, under uniform oriented deletion, every optimal mean survivor cost. It does not fix full-recovery complexity.

\begin{theorem}[Matched-degree separation]\label{thm:separation}
Let $q\ge2$ be a power of two, and put $s=2q$, $n=s^2$ and $d=2s$. There are two $q$-message encoders $A$ and $B$ with the same degree at every vertex and color on a common labeled vertex set. Every vertex has degree $d-1$ in one class and $d$ in the other classes; every class has exactly $d$ deficient vertices and $d(n-1)/2$ edges. Moreover,
\[
 D(A)=D(B)=d-1,
\]
\begin{equation}\label{eq:separation}
 T(A)=2q^2+2q-1,\qquad T(B)=4q^2-2q.
\end{equation}
The value $T(A)$ is minimal among all encoders with survivor cost at most $d-1$. Both encoders also minimize the uniform mean survivor cost.
\end{theorem}

\subsection{Two constructions on a common labeled vertex set}
Let $F=\F_s$ be a field of characteristic two, fix a bijection $e:F\to\Z/s\Z$, and write $h(j)=\lfloor j/2\rfloor$ for the least nonnegative representative $j$ of a residue modulo $s$. Put $p(x)=h(2e(x))$, so every label has exactly two preimages.\footnote{The doubling in $2e(x)$ takes place in the cyclic group $\mathbb Z/s\mathbb Z$, followed by its least nonnegative representative. It is not field multiplication by $2$, which would vanish in characteristic two. The bijection $e$ only supplies labels; no compatibility with field addition is assumed.} We use vertices $(x,y)\in F^2$ and define both encoders on this same set.

For the block encoder, assign the pair of vertices $(x,y),(x',y')$ the label
\[
 A(\{(x,y),(x',y')\})=h(e(x)+e(x')).
\]
For the affine encoder, set
\[
 B(\{(x,y),(x',y')\})=p\left(\begin{cases}
 (y'-y)/(x'-x),&x'\ne x,\\
 x+(y'-y),&x'=x.
 \end{cases}\right).
\]
All arithmetic in the argument of $p$ is in $F$. Characteristic two ensures symmetry also on the vertical pairs. Temporarily include diagonal partners in each encoder's count. For $A$, fixing $x$ and a color leaves two choices of $x'$ and $s$ choices of $y'$. For $B$, for each fixed $x'$ the displayed field expression is a bijective function of $y'$, leaving two choices of $y'$. Thus both counts are $2s$ for every vertex and color. Removing the diagonal lowers the degree precisely in color $p(x)$, the same for the two encoders without any relabeling. Each color has $2s=d$ deficient vertices. Summing degrees yields $d(n-1)/2$ edges per class.

This comparison fixes vertex names as well as color names. Equality after independently relabeling the two constructions would be weaker; the displayed formulas give the same deficient color $p(x)$ at the very same vertex $(x,y)$.

The sum of the degrees at each vertex is $n-1=qd-1$. Hence some degree is at least $d$, and our encoders attain the smallest possible maximum degree. For uniform oriented deletion, a class-neighborhood of size $r$ has optimal total query cost $F(r)=r(r+1)/2-1$ when $r\ge1$, and $F(0)=0$. The query counts are $1,2,\ldots,r-1,r-1$: the last candidate is inferred after all earlier tests fail. The total is therefore the displayed $F(r)$.\footnote{Uniform oriented deletion means that each ordered pair $(a,b)$ of distinct vertices has probability $1/[n(n-1)]$, with $a$ deleted and $b$ surviving. Equivalently, select an unordered hidden pair uniformly and then choose either endpoint for deletion with probability $1/2$. The mean is not an average over message classes with equal weights unless their sizes agree.} The discrete increments are nondecreasing; redistributing a fixed row sum to nearly equal degrees minimizes the sum of these costs. The common degree table has exactly that balanced form, proving both mean optimality assertions (Appendix~\ref{app:mean}).

\subsection{Exact full cost of the block encoder}
Fix a color $c$. In coordinates $e(x)-c\pmod{s}$, two distinct vertices are adjacent exactly when their block positions sum to $0$ or $1$ modulo $s$. Each of the $s$ blocks has $s$ vertices. To construct a scan in reverse, begin with all blocks $q+1,\ldots,2q-1$ and a single vertex of block zero. This is independent: the sum of any two of the high positions is neither $0$ nor $1$ modulo $s$, and none is compatible with block zero.

The initial set has $(q-1)s+1$ vertices. Add the other $s-1$ vertices of block zero, then all $s$ vertices of block $q$, then all remaining vertices. At addition $k$, the new vertex must have at most $k$ neighbors in the set already present. During the first stage, its neighbors already present are confined to block zero and number at most $k$. At the start of the second stage, its earlier neighbors are confined to block $q+1$ and number $s$; subsequent additions raise both the available allowance and the possible neighbor count by at most one. In the third stage, the allowance starts at $2s$, which bounds every degree. Reversing the additions gives a valid negative-path scan of length
\[
 s^2-((q-1)s+1)=qs+s-1=2q^2+2q-1.
\]
The lower bound~\eqref{eq:capped-lower} equals this length because $n+d=s^2+2s$ is even. Thus $A$ attains the joint optimum.

\subsection{Exact full cost of the affine encoder}
Fix color $c$ and let $a,b$ be the two field elements of $p^{-1}(c)$. The maps $(x,y)\mapsto y-ax$ and $(x,y)\mapsto y-bx$ each take $s$ values and are jointly injective. Every collision between distinct points in either map gives an edge of color $c$. Consequently any $s+1$ points contain at least two distinct edges, one collision from each map. The residual set in the scan characterization therefore contains at most $s$ points, so $T(B)\ge n-s$.

For the upper bound, choose a nonvertical slope $k\notin\{a,b\}$, and enumerate its parallel lines as $L_0,\ldots,L_{s-1}$. These lines are independent. A point on one line has two neighbors along the color's nonvertical slopes in every other line, and possibly one vertical neighbor. For two distinct lines, the vertical difference of their intercepts is fixed, and the color of the vertical edge at first coordinate $x$ is $p(x+\delta)$ for that fixed difference $\delta$. Exactly two first coordinates have color $c$. Therefore at least $s-2$ points on the second line have no vertical neighbor of this color on the first.

Choose distinct such points $w_1,w_2\in L_1$. Write $u,v$ for the two neighbors of $w_1$ in $L_0$. Start the reverse scan from $(L_0\setminus\{u\})\cup\{w_1\}$, which has $s$ vertices and precisely one edge. Add $u$ (one earlier neighbor), then $w_2$ (two earlier neighbors), and then the rest of $L_1$ (at most three earlier neighbors each). This uses $s$ additions. Start $L_2$ with a point having no vertical neighbor of color $c$ on $L_0$: it has at most five neighbors in the first two lines, within the allowance $s+1\ge5$. Every remaining point of $L_2$ has at most six such neighbors. After finishing $L_2$, the allowance is at least $2s+1$ for every remaining addition, larger than the maximum degree. Thus the reverse scan reaches all $n$ vertices in $n-s$ additions. Proposition~\ref{prop:scan} gives full recovery within $n-s=4q^2-2q$ tests. This completes the proof of Theorem~\ref{thm:separation}.\hfill$\square$

\begin{table}[htbp]
\centering
\caption{Exact optimal decoder costs for the two fixed encoders. Both columns use the same degree matrix and the minimum survivor budget.}
\label{tab:separation}
\begin{tabular}{rrrrrr}
\toprule
$q$ & $n$ & Survivor & Block full & Affine full & Difference\\
\midrule
2&16&7&11&12&1\\
4&64&15&39&56&17\\
8&256&31&143&240&97\\
16&1,024&63&543&992&449\\
32&4,096&127&2,111&4,032&1,921\\
\bottomrule
\end{tabular}
\end{table}

The gap is $2q^2-4q+1$, and
\[
 2-\frac{T(B)}{T(A)}=\frac{6q-2}{2q^2+2q-1}\longrightarrow0.
\]
By Theorem~\ref{thm:factor} no larger limiting ratio is possible. The leading constant is sharp even when the competing encoder has the identical labeled degree table and also minimizes survivor cost. The optimal additive correction under this additional restriction remains open.

\begin{corollary}[Exact additive sharpness for unrestricted competitors]\label{cor:additive}
For each parameter pair $n=4q^2$, $d=4q$ in Theorem~\ref{thm:separation}, equality in $T(g)+d\le2T(f)+1$ is attained when empty message classes are allowed.
\end{corollary}
\begin{proof}
Take $f=A$ and assign every pair to one color in $g$. The only nonempty class of $g$ is $K_n$. An adversary may answer the decoder's very first query positively. All $n-1$ other vertices are then still possible partners, and singleton tests require $n-2$ further queries in the worst case. This is a feasible branch for every possible first query. Together with the universal upper bound this gives $T(g)=n-1$. Substitution yields $T(g)+d=4q^2+4q-1=2T(A)+1$.
\end{proof}
This corollary concerns the unrestricted competing encoder. It does not assert equality of the additive bound for every $(n,q,d)$ or under the matched-degree constraint. The cyclic-sum and original affine witnesses used in the earlier finite studies are preserved in Appendix~\ref{app:original-witnesses}.

\section{The complete four-bit trade-off}\label{sec:frontier}
The preceding theorem compares encoders at the smallest survivor cap. We now optimize over encoders at every full-recovery budget for a fixed population and message space. Lower bounds alone do not determine this frontier: a separate existence argument must assign every pair to a message while meeting all scan and degree constraints simultaneously. This section combines the analytic bound with finite certificates that establish attainment at each change point.

We now fix $n=1{,}024$ and $q=16$. The total number of pairs is $M=523{,}776$, giving mean class size $32{,}736$.

\begin{theorem}[Four-bit frontier]\label{thm:frontier}
Full recovery is impossible for $T<256$. For $256\le T\le543$,
\begin{equation}\label{eq:frontier}
 D^*(T)=\min\{d\in\{1,\ldots,T\}:d(2T+1-d)\ge65{,}470\}-1.
\end{equation}
For every $T\ge543$, $D^*(T)=63$.
\end{theorem}
\begin{proof}
At $T=255$ the uncapped per-class capacity is $32{,}641<32{,}736$. For $T\ge256$ the least passing cap satisfies $d\le T$, and~\eqref{eq:linearcapacity} reduces the capacity condition to the quadratic inequality in~\eqref{eq:frontier}. The incidence condition requires $d\ge64$ at every budget.

For attainment, split the integer interval $[256,543]$ into maximal runs on which the lower bound is constant. There are $124$ run starts. At each start, an explicit partition and one scan per class satisfy Proposition~\ref{prop:scan}. The finite verification is described below and recorded with the accompanying certificates and reviewer code. Reusing the corresponding encoder throughout a run proves the remaining integer budgets. The endpoint encoder works for all larger budgets.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.93\linewidth]{figures/frontier.pdf}
\caption{The exact minimum worst-case survivor cost for each feasible full budget. Each point optimizes over encoders; a single encoder need not attain different points. The line follows the integer-valued formula in~\eqref{eq:frontier}.}
\label{fig:frontier}
\end{figure}

The first $18$ additional full tests lower the survivor optimum from $238$ to $175$. At the opposite end, lowering it from $64$ to $63$ requires seven additional full tests beyond $536$. Small degree caps constrain many early scan ranks at once; the final ranks still lose one possible partner per step.

\begin{table}[htbp]
\centering\small
\caption{Selected points and capacity margins. Margins use the first budget in each row. The last column is the deficit per class on average at one fewer survivor test.}
\label{tab:margins}
\begin{tabular}{rrrrr}
\toprule
Full budget & $D^*(T)$ & $d$ & $B(T,d)-32{,}736$ & $32{,}736-B(T,d-1)$\\
\midrule
256&238&239&8&10\\
266&191&192&1&74\\
274&175&176&89&10\\
279&167&168&109&3\\
398--401&92&93&1&305\\
536--542&64&65&25&447\\
543&63&64&1&479\\
\bottomrule
\end{tabular}
\end{table}

At $T=398$, $d=93$, the $306$ early ranks have capacity $93$ and the last $92$ have capacities $92,91,\ldots,1$. These first-hit positions sum to exactly $32{,}736$. The supplied scans miss no edge, so every position is occupied in every class. This tight accounting is useful because it makes a defective certificate immediately detectable. It does not remove the need to construct a globally consistent edge partition.

\subsection{Constructing and checking the witnesses}\label{sec:finite-method}
Construction and validation perform different jobs. The constructor searches for a coloring and ordered scans; it may use heuristics because a successful output is subsequently checked. The validator takes only the completed certificate and the stated budgets and verifies the exact conditions in Proposition~\ref{prop:scan}. A failed or stalled constructor cannot establish that no certificate exists.

The construction separates an edge's first-hit responsibility from the degree it consumes at its other endpoint. Write vertices as $(r,a)$ with $0\le r<64$ and $a\in\Z/16\Z$. For a full budget below $543$, select $64$ distinct full translation orbits of $K$-subsets of the message labels, where $K=\lfloor T/64\rfloor$. Each layer assigns one vertex from each row to each message; alternating the row order across layers and using an unused offset for a partial last layer produces $T$ distinct scan vertices per message.

If $x$ occupies rank $i$ in class $c$, reserve
\[
 a_c(x)=\min(d,T+1-i)
\]
outgoing positions and $d-a_c(x)$ incoming positions. Set $a_c(x)=0$ for an unscanned vertex. An orientation $x\to y$ in class $c$ is allowed only when $a_c(x)>a_c(y)$. This is a sufficient construction rule, not a necessary condition for every decodable graph. Assign the most constrained edges first, using augmenting paths to preserve the outgoing capacities. Exchanges between two edges with the same source then repair incoming excess without changing the first-hit counts. A stalled search is inconclusive and is never treated as an impossibility proof.

The original series uses $123$ searched partitions and an explicit half-block construction at $543$ tests. The later implementation derives the required budgets directly from the counting bounds and uses both addition modulo $16$ and XOR translation. Each series contains $124$ certificates, and the two share the cyclic endpoint from~\eqref{eq:cyclic}, leaving $247$ distinct additional certificates. Their different bytes do not establish nonisomorphism.

Verification is independent of the search heuristic. A certificate specifies the ordered scans and one message for every lexicographic pair. A decoder reconstructs the adjacency lists, checks the degree cap, first-hit allowances and residual edge, and then executes full recovery on every pair and survivor recovery on both oriented deletions. Each series contains $64{,}948{,}224$ full inputs and $129{,}896{,}448$ survivor inputs. Both announced maxima occur at every run start. Exact results, seeds, byte-format conventions and replay status are separated from the mathematical proof in Appendix~\ref{app:evidence}.

The certificate establishes a universal statement over the finite input domain: every pair and each of its two deletions decodes within the announced budgets. The lower-bound calculation is independent of the construction search, so agreement of the two proves an optimum rather than merely a performance measurement. Counts of tested inputs should nevertheless not be interpreted as a statistical sample size, and multiple certificates from one construction family are not independent scientific replications.\footnote{The exact frontier uses no fitted parameters or confidence intervals. Its uncertainty concerns the correctness of the mathematical statement, the validator and the correspondence between files and claims, rather than sampling error. The evidence appendix records those checks separately.}

These are exhaustive checks of finite, synthetic instances. The original and regenerated series share the research team and the mathematical construction. They provide internal computational reproduction, not external replication or evidence about the performance of deployed archives.

\section{Inference at the population boundary}\label{sec:population}
The term $1$ in~\eqref{eq:capacity} represents a pair inferred without observing a mark. Its contribution is small in the total edge count but decisive at tight budgets. Changing the population removes edges from every class, while reducing a scan budget removes a first-hit position from every class. These changes need not balance. The conservation identity measures the resulting discrepancy and limits how much of it can be absorbed by all-negative inference.

Put $N=qd$ and
\[
 t_0=\left\lfloor\frac{(q+1)d-1}{2}\right\rfloor,
\]
where $q,d\ge2$. Throughout this section the survivor cap is $d-1$.

\begin{theorem}[Neighboring populations]\label{thm:population}
For $n=N+\sigma$ with $\sigma\in\{-1,0,1\}$, the minimum full budget is $t_0+\sigma$, except that $\sigma=1$ is infeasible for every budget when $(q+1)d$ is odd. For $n=N-2$, even $d$ and $q\ge6$, the minimum is $t_0-2$.
\end{theorem}

The parity exclusion is an incidence obstruction: at $n=N+1$ every vertex must have degree $d$ in every color. An odd total degree in a class is impossible. The remaining lower bounds follow by substitution in~\eqref{eq:bounds}. Appendix~\ref{app:cyclic-general} gives the cyclic encoder and scan at $N$ and $N+1$; Appendices~\ref{app:remove-one} and~\ref{app:remove-two} give the edge transfers needed below $N$. The two-removal claim is restricted to the stated even-degree range.

Suppose now that $(q+1)d$ is even, remove $r\ge0$ vertices from the ground set, and ask for $T=t_0-r\ge d-1$. Substituting $n=qd-r$ into~\eqref{eq:conservation} gives
\begin{equation}\label{eq:triangular}
 E=\binom{r+1}{2}+U.
\end{equation}
Thus $r(r+1)\le2q$ is necessary for the proposed sequence of one-test savings. Removing the next vertex eliminates $qd-r-1$ pairs, but removing one scan rank from each class eliminates $qd$ first-hit positions. The cumulative difference is the triangular term in~\eqref{eq:triangular}.

For $q=16$, $d=64$, the required numbers of inferred edges for $r=0,\ldots,6$ are $0,1,3,6,10,15,21$. The first six targets are attained. The seventh exceeds the one-edge inference allowance in each of the sixteen classes.

\begin{table}[htbp]
\centering\small
\caption{Exact full budgets at survivor cap $63$. The fourth column minimizes all-negative outcomes among optimal-depth encoders. The last requires every execution to observe a positive answer.}
\label{tab:population}
\begin{tabular}{rrrrr}
\toprule
Vertices & Pairs & Full optimum & Inferred pairs & Positive-answer optimum\\
\midrule
1,025&524,800&544&0&544\\
1,024&523,776&543&0&543\\
1,023&522,753&542&1&543\\
1,022&521,731&541&3&542\\
1,021&520,710&540&6&541\\
1,020&519,690&539&10&540\\
1,019&518,671&538&15&539\\
1,018&517,653&538&0&538\\
\bottomrule
\end{tabular}
\end{table}

The tight case also forces structure before an encoder is known.
\begin{samepage}
\begin{proposition}[Forced independent prefixes]\label{prop:prefix}
For any family of scans certifying $(n,q,d,T)=(1{,}019,16,64,538)$, at least fifteen classes have first $475$ scan vertices that are independent and all have degree $64$.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:triangular} gives $E=15+U\le16$, so at most one first-hit position is vacant across all classes. At least fifteen scans have no vacancy. Their first $538-64+1=475$ ranks each first hit $64$ edges. The degree cap leaves no edge from any such vertex to an earlier scan vertex.
\end{proof}
\end{samepage}

At $1{,}018$ vertices, a $537$-test decoder has capacity $16B(537,64)=517{,}648$, five edges short of the required $517{,}653$. A restriction of the $1{,}019$-vertex witness attains $538$ tests and eliminates its all-negative outcomes. Details of these finite attainments are in Appendix~\ref{app:deeper}. Here removing vertices changes the ground set before encoding; it is distinct from certified deletion of one endpoint after encoding.

\section{Validation, fixed queries and canonical updates}\label{sec:extensions}
The same model permits several precise restrictions on the decoder. They answer different questions and need not be attained by the same encoder. In the first variant the supplied identity is no longer trusted. In the second the query list cannot adapt to answers. In the third the message must be maintained under a specified edit. Keeping these changes separate prevents a comparison from attributing savings to the wrong source of information or flexibility.

\subsection{Validating a deletion claim}

If a supplied deletion claim may be false, the decoder instead probes the original pair, returns the other endpoint when the claim is true, and rejects it otherwise. For the four-bit instance, the optimum cost of this validation-and-recovery task is exactly $D^*(T)+1$ at every feasible full budget. Checking the claimed endpoint first gives the upper bound. A saturation argument excludes any global improvement; Appendix~\ref{app:validation} gives the proof. This model assumes access before the edit and does not address cryptographic authentication.

\subsection{Fixing the queries before receiving answers}
For a fixed encoder, survivor recovery already admits a nonadaptive schedule: query all but one possible survivor. Requiring the full-recovery list to be fixed after seeing the message and before seeing any answers can nevertheless increase full cost and change the joint optimum. At survivor budgets $63,64,65,66$, the exact fixed-list full budgets are $1{,}008$, $1{,}004$, $994$ and $970$, respectively. Appendix~\ref{app:fixed} derives the omitted-vertex bound and gives attaining constructions.

\subsection{Maintaining the canonical message after replacement}
For a certified replacement, the updater knows the old message, the removed endpoint $a$, and a fresh inserted vertex $b$. It must output the canonical message for the new pair using the same encoder, with no extra retained state. If $S=N_c(a)\setminus\{b\}$ is the nonempty set of possible survivors, its exact local update cost is
\begin{equation}\label{eq:update}
 |S|-\max_j\bigl|\{y\in S:f(\{b,y\})=j\}\bigr|.
\end{equation}
The updater can query all candidates outside the largest next-message class and infer that class after misses. Conversely, fewer queries can leave two different outputs possible. Identifying the survivor itself is unnecessary. The expression measures how many candidates must be excluded before every remaining candidate produces the same required message. If several survivors have the same next message, the updater may leave those survivors unresolved without making any error. This distinction between recovering a hidden item and computing a function of it is what permits update costs below survivor-recovery costs.\footnote{``Canonical'' means that the output must equal the already fixed encoder evaluated on the new pair. Allowing a new encoder, an auxiliary record, or persistent state from earlier updates would define a different maintenance problem.}

Zero-read canonical maintenance imposes a stronger structural condition. At $n=qd$, with even $q\ge2$ and $d\ge2$, the optimal adaptive full budget under survivor cap $d-1$ becomes $(q/2+1)d-2$, and the fixed-list optimum becomes $n-q/2-1$. The proof in Appendix~\ref{app:updates} shows why indistinguishable survivors force equal-size blocks and a symmetric Latin-square coloring. For $n=1{,}024$, $q=16$, this yields the comparison in Table~\ref{tab:restrictions}.

\begin{table}[htbp]
\centering
\caption{Exact minimum full tests at survivor cap $63$, under alternative query and update restrictions. Encoders are optimized separately in each entry.}
\label{tab:restrictions}
\begin{tabular}{lrr}
\toprule
Full decoder & Update reads allowed & Zero update reads\\
\midrule
Adaptive &543&574\\
Fixed list &1,008&1,015\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Uniform mean survivor cost}
Average cost introduces another objective. Under a uniform distribution over oriented deletions, a neighborhood of size $x$ has optimal total survivor cost $F(x)=(x-1)(x+2)/2$ for $x\ge1$, with $F(0)=0$. The mean is therefore determined entirely by the degree matrix. At the $543$-test endpoint, the forced degrees $63$ and $64$ attain the global minimum mean $33{,}996{,}800/1{,}047{,}552\approx32.45357$. Earlier regenerated frontier encoders improve on the original means while retaining the same worst-case optima, but those intermediate means are not proved optimal. Appendix~\ref{app:mean} gives the lower bound and the full comparison.

\section{Discussion and limits}\label{sec:discussion}
The results identify two separate requirements for a useful shared index. Small neighborhoods limit survivor search. Efficiently arranged neighborhoods limit full recovery. The matched-degree theorem demonstrates that satisfying the first requirement optimally can leave almost a factor of two in the second, even after class sizes and every local degree have been fixed.

The four-bit frontier is a finite existence result: at every budget, some partition attains the necessary bounds. It does not imply that an arbitrary balanced partition is efficient, that one encoder attains the whole frontier, or that the construction heuristic succeeds at untested parameters. Likewise, the $1{,}019$-to-$1{,}018$ plateau follows from exact capacity and explicit witnesses, not from a smooth approximation in the population size.

The model deliberately isolates query complexity. It does not charge encoding time, code-description length, message access or the computation needed to form candidate lists. The certificate supplying a deleted identity is an additional information source. All instances are synthetic, and the uniform deletion measure is a mathematical choice rather than an estimated workload. No conclusion about learned memory, internal model state, physical storage latency or practical archive throughput follows from these results alone.

The finite checks and the written proofs have different scopes. Exhaustive decoding verifies a specified encoder on all its inputs. A search timeout gives no lower bound. A proof for an infinite family is not established by checking several field sizes. The general formal supplement proves the comparison, growth criterion, mean-optimality assertions and matched-degree existence theorem using the block and affine constructions above. A separate archive records the later complete replay of the earlier formal sources and certificate bridge. Its combined export was accepted by three external kernels. The full finite frontier, alternative historical constructions, and the new additive equality corollary are not claimed as unconditional Lean theorems in that supplement. Appendix~\ref{app:evidence} separates kernel verification, finite computation and the remaining limits on statement review and novelty.

\subsection{Open problems}
The main unresolved existence question is whether the two scalar conditions are sufficient in general. For $n\ge2$, $q,d\ge1$ and $T\ge0$, does
\[
 \binom n2\le q\min\left\{1+\sum_{i=1}^{T}\min(i,d),\left\lfloor\frac{nd}{2}\right\rfloor\right\}
\]
always admit a partition into $q$ graphs of maximum degree at most $d$, each searchable in $T$ singleton tests? The matched-degree separation does not answer this question: it obstructs a particular partition, while an impossibility result must exclude every partition. Cases with little unused capacity are natural targets because~\eqref{eq:conservation} can force strong structural conditions.

The best canonical replacement cost at $(T,D)=(543,63)$ remains between $1$ and $32$. The lower endpoint follows from the zero-read classification; the upper endpoint is attained by the stored half-block encoder. Without a survivor constraint, the unrestricted fixed-list full optimum remains between $281$ and $314$. The intermediate mean-cost frontier is also unresolved. Improving either interval requires a new construction or a stronger structural lower bound. The optimal finite additive correction when both encoders have identical degree tables is also open.

\section{Conclusion}
A certified deletion reduces recovery to a search within one neighborhood. Full recovery requires the encoder to organize all neighborhoods into a decision structure. We have established a universal factor-two bound and proved it asymptotically sharp even for encoders with identical labeled degree tables and optimal survivor recovery. The additive inequality is attained exactly on an infinite parameter family for unrestricted competitors. The complete four-bit frontier gives a complementary finite characterization of the joint design problem. The common principle is that a degree table specifies how many candidates remain after one endpoint is known, while the arrangement of edges determines how efficiently that endpoint can be found.

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}
\subsection*{Authorship and AI assistance}
Justin Candler directed the research program and selected the joint recovery question. Under his direction, OpenAI ChatGPT contributed constructions, proofs, software, analyses and manuscript text. Claude and Gemini commented on the preceding draft; a Claude review prompted the correction of the affine reverse order. The research record includes AI-assisted mathematical, computational, formal-verification and editorial checks. This closing revision adds written mathematical and literature review, source-and-receipt reconciliation, and document validation; it performs no new kernel replay or large certificate census. These contributions do not constitute independent human review. The author is responsible for the submitted statements, evidence and disclosures.

\subsection*{Data and code availability}
The standalone reviewer kit regenerates the two later finite-frontier series without access to the research repository or a private account. It requires Python and a C++17 compiler. The finite evidence includes the original witnesses, auxiliary studies and formal records. The internal reproduction checked the original archive and standalone kit as detailed in Appendix~\ref{app:evidence}. The separate general-theorem proof archive preserves the pinned sources, dependency revisions, declaration ledger, dependency-closed proof export and kernel receipts. Data, code and both proof archives accompany the paper at \href{https://doi.org/10.5281/zenodo.25176827}{Zenodo, 10.5281/zenodo.25176827}.

\clearpage
\appendix
\section{Cyclic encoders at \texorpdfstring{$n=qd$ and $n=qd+1$}{n = qd and n = qd + 1}}\label{app:cyclic-general}
This appendix proves the upper bounds in Theorem~\ref{thm:population} at and above $N=qd$. Throughout, $q,d\ge2$ and the parity exclusion in that theorem is respected. On residues modulo $N$, use the cyclic rule
\[
 f(\{x,y\})=\left\lfloor\frac{(x+y)\bmod N}{d}\right\rfloor.
\]
Temporarily allowing self-partners gives exactly $d$ partners per vertex per color; removing them gives the degree cap. At $n=N+1$, add a vertex $\infty$ and color $\{\infty,x\}$ by the dropped self-partner color $\lfloor((2x)\bmod N)/d\rfloor$. If $N$ is odd, doubling permutes the residues. If $N$ is even, feasibility forces even $d$, and each interval of $d$ residues contains $d/2$ even residues with two preimages each. Thus $\infty$ has degree $d$ in every color.

\subsection{Normal form and scan}
In color $c$, put $a=0$ if $N$ is odd and $a=cd\bmod2$ otherwise. Subtract a shift $s$ satisfying $2s\equiv cd-a\pmod N$. Finite adjacency is now determined by sums in $[a,b]$ modulo $N$, where $b=a+d-1$. Define
\[
 l=\lfloor b/2\rfloor,\qquad w=\lceil(N+a)/2\rceil,\qquad r=\lfloor(N+b)/2\rfloor.
\]
The vertices with dropped self-partners form two cliques,
\[
 L=[a,l],\qquad H=[w,r].
\]
The remaining arcs $P=[l+1,w-1]$ and $Q=[r+1,N-1]\cup[0,a-1]$ are independent. Sums within $P$ lie strictly between $b$ and $N+a$. Representing $Q$ by $[r+1,N+a-1]$, its sums lie strictly between $N+b$ and $2N+a$.

Scan $P$ first. Every rank first hits $d$ edges. If $\infty$ is present, scan it next; its $d$ neighbors are still untested. Process $L$ from $l$ downwards and $H$ from $w$ upwards. No edges join these two cliques, because $a+w>b$ and $l+r<N+a$, using $N\ge2d$.

For $x\in L$, its partner interval $[a-x,b-x]$ contains exactly $x$ members of $Q$ modulo $N$: $x-a$ negative entries, together with zero when $a=1$. For $y\in H$, the partner interval $[N+a-y,N+b-y]$ contains $N+b-y-r$ members of $Q$. Including later clique neighbors, the counts at zero-based step $i$ are
\[
 L:\ 2l-a-2i,\qquad H:\ N+b-2w-2i.
\]
Merge these sequences in nonincreasing order and omit zero counts. No edge remains after the resulting scan.

Write $m=\lfloor N/2\rfloor$, $h=\lfloor d/2\rfloor$ and $R=T-|P|-\ind_{\{n=N+1\}}$, where $T=t_0$ at $N$ and $T=t_0+1$ at $N+1$. The cases are:
\begin{center}\small
\begin{tabular}{ccccc@{\hspace{1.3em}}c}
\toprule
$d$&$N$&$a$&$|P|$&Positive suffix counts&$R$\\
\midrule
$2h$&$2m$&0&$m-h$&$2h-1,2h-2,\ldots,1$&$2h-1$\\
$2h+1$&$2m+1$&0&$m-h$&$2h,2h-1,\ldots,1$&$2h$\\
$2h+1$&$2m$&0&$m-h-1$&$2h,2h-2,\ldots,2$, each twice&$2h+1$\\
$2h+1$&$2m$&1&$m-h$&$2h-1,2h-3,\ldots,1$, each twice&$2h$\\
\bottomrule
\end{tabular}
\end{center}
In every row $R\ge d-1$, so a hit at the last prefix rank leaves room for $d-1$ partner tests. At suffix rank $k$, the count is at most $R+1-k$. In the third row the scan ends one position before the full budget, leaving one partner test available. Proposition~\ref{prop:scan} proves the claimed upper bounds.

\subsection{Lower bounds and the parity case}
At one test below the proposed threshold for $n=N$ or $N+1$, the excess of $M/q$ above $B(T,d)$ is $d-1$ when $(q+1)d$ is even, and $d/2-1$ otherwise. For $n=N-1$, add $1/q$ to those differences. They are positive; in the odd-product case, $d$ is odd and at least three. These calculations use~\eqref{eq:linearcapacity}. The only small case outside its direct use is $q=d=2$, $n=N-1=3$, where three pairs exceed the two zero-test cells.

At $n=N+1$, the total degree $n-1=qd$ forces degree $d$ in every class at every vertex. If $(q+1)d$ is odd, then $d$ is odd and $q$ is even; $n=qd+1$ is also odd, so $nd$ is odd. This excludes every partition by the handshake identity. In the other cases the construction above applies. For the two-removal range, Equation~\eqref{eq:triangular} excludes a further one-test saving: it would require an additional $qd$ missed first-hit positions, exceeding the $q$ residual-edge allowance.

For $q=3$, choosing $d=\lceil(n-1)/3\rceil$ gives $n-3d\in\{-1,0,1\}$ with no parity exclusion. Combined with the matching case in Appendix~\ref{app:small-degree}, this determines the full optimum at the minimum survivor budget for every $n\ge2$.

\section{Removing one coordinate}
\label{app:remove-one}
This construction removes one coordinate while saving one full-recovery test. Simply restricting a scan may leave an overfull first-hit bucket. The proof identifies that bucket and transfers an edge into a class that can accommodate it, checking both degree and scan allowances after the transfer.

Let $q,d\ge2$, $N=qd$, and
\[
 t_0=\left\lfloor\frac{(q+1)d-1}{2}\right\rfloor.
\]
We construct an encoder on $N-1$ coordinates with degree cap $d$ and full recovery budget $T=t_0-1$. For $q\ge3$, the corresponding survivor budget $d-1$ is minimal, since $q(d-1)<(N-1)-1$. For $q=2$ this need not be the minimum survivor budget; the result fixes the cap $d$.

Start with the cyclic encoder on the residues modulo $N$,
\[
 f(\{x,y\})=\left\lfloor\frac{(x+y)\bmod N}{d}\right\rfloor,
\]
and delete residue $0$. In color $c$, use normalized coordinates obtained by subtracting $s$, where $2s\equiv cd-a\pmod N$, with $a=0$ if $N$ is odd and $a=cd\bmod2$ otherwise. Put $b=a+d-1$ and
\[
 l=\lfloor b/2\rfloor,\qquad
 w=\lceil(N+a)/2\rceil,\qquad
 r=\lfloor(N+b)/2\rfloor.
\]
The two clique arcs are $L=[a,l]$ and $H=[w,r]$. The independent arcs are
\[
 P=[l+1,w-1],\qquad
 Q=[r+1,N-1]\cup[0,a-1].
\]
In color $0$ take $s=0$. The arcs $P$ and $Q$ have the same size, denoted by $p$.

The cyclic construction can begin with either independent arc. After a $Q$ prefix, scan $L$ upwards from $a$ and $H$ downwards from $r$. At zero-based step $i$, the respective remaining-neighbor counts are
\[
 d-1-a-2i,\qquad 2r-N-a-2i.
\]
Indeed, the original neighbors in $P$ number $b-x-l$ for $x\in L$ and $w-N-a+y$ for $y\in H$. Adding the later clique neighbors gives the displayed counts. Merge the positive counts in nonincreasing order. This produces the same suffix capacities as the construction beginning with $P$. In particular, when $a=0$, the vertex $0\in L$ can be the first suffix vertex and has $d-1$ later neighbors.

For $c\ne0$, the deleted vertex has no dropped self-partner in color $c$, so it lies in one of the independent arcs. Begin with that arc and omit the deleted vertex. Every suffix rank then moves one position earlier, and the surviving prefix counts fit. In color $0$, begin with $Q$. If $(q+1)d$ is odd, the old suffix budget was $d$. Decreasing it to $d-1$ still accommodates every prefix hit. Omitting vertex $0$, the first suffix row, moves every subsequent row one position earlier. This proves the odd-parity case without recoloring.

\subsection{The exceptional pair when \texorpdfstring{$(q+1)d$}{(q+1)d} is even}

Now every old suffix has budget $d-1$. Color $0$ retains $p$ prefix vertices with $d$ partners each, although the last prefix rank has room for only $d-1$. Transfer one pair $xy$ from color $0$ to a color $j$, choosing exactly one endpoint in $Q$ of color $0$, and place that endpoint last in the prefix. After omitting vertex $0$, the remaining suffix counts are $d-2,\ldots,1$, an empty list when $d=2$. The receiving color will infer the transferred pair on its all-negative branch.

Write $S_c=[cd,(c+1)d-1]$ in the original coordinates. Every surviving vertex in $S_c$ has one spare degree in color $c$, because its edge to $0$ has been removed. A dropped self-partner also leaves one spare degree. The identity
\[
 \binom{N-1}{2}=q\{B(t_0-1,d)-1\}+1
\]
shows that at least one all-negative pair is necessary, including when $q=d=2$.

\subsection{Even degree, and odd degree with \texorpdfstring{$3\mid q$}{3 dividing q}}

Let $j$ be the nearest integer to $q/3$ and put
\[
 x=\frac{N+jd}{2},\qquad
 u=\max\left(0,\frac{(q-3j)d}{2}\right),\qquad
 y=jd+u.
\]
In the odd case, $q$ is odd and $j=q/3$ is odd, so these quantities are integers. We have $1\le j\le q-1$, $0\le u\le d/2$, $x\in Q$ in color $0$, and $y\in S_j$. Moreover,
\[
 x+y-N=\frac{(3j-q)d}{2}+u\in[0,d-1],
\]
so $xy$ originally has color $0$.

In color $j$, use the shift $s=x$, which gives $a=0$. The deleted position $N-x=(q-j)d/2$ lies in $P$, including at $q=2$. Thus $x'=0$ is the unscanned zero-count vertex of $L$, while $y'=x+u$ lies in $Q$. For $q\ge3$, $N-x\ge d$ because $j\le q-2$, and $u<d$; at $q=2$, $j=1$, $u=0$, and $x=3d/2<N$. Hence $x\ne y$, since $x-y=N-x-u>0$. Also $y\notin Q$ of color $0$: if $j=q/2$ then $u=0$, and if $j<q/2$ then $y\le N/2$. At $q=4$, $j=1$ and $y'=3d<N$. The transferred edge is the unique pair on the receiving cell's all-negative branch, and both endpoint degrees remain within the cap.

\subsection{Odd degree with \texorpdfstring{$q\equiv1\pmod3$}{q = 1 modulo 3}}

Write $d=2h+1$ and $q=3k+1$. Under the present parity assumption, $k\ge2$ is even. Set
\[
 j=2k,\qquad s=kd,\qquad x=s+h,\qquad y=jd+h+1.
\]
The sum $x+y=N$ gives color $0$, and only $y$ belongs to its $Q$ arc. In receiving color $j$, the deleted position $N-s$ lies in $Q$, so begin with $Q$. Then $x'=h$ is the unscanned zero-count vertex of $L$, and $y'=kd+h+1$ lies in $P$, since
\[
 \lfloor N/2\rfloor-y'=kd/2-1\ge0.
\]
Vertex $x$ has a dropped self-partner in this color, while $y\in S_j$ because $h+1\le d-1$. Transfer $xy$ to color $j$ and infer it after all misses.

\subsection{Odd degree with \texorpdfstring{$q\equiv2\pmod3$}{q = 2 modulo 3}}

Write $d=2h+1$ and $q=3k+2$ with $k\ge1$ odd. Put
\[
 j=k,\quad v=2k+1,\quad x=vd+h,\quad y=(j+1)d-1,\quad z=vd.
\]
Transfer $xy$ from color $0$ to color $j$, and $xz$ from color $j$ to color $v$. These are the correct source colors because
\[
 x+y-N=h-1,\qquad x+z-N=jd+h.
\]
Only $x$ of the first pair lies in the $Q$ prefix of color $0$.

In color $j$, use $s=vd=(N+jd)/2$. The deleted position $(k+1)d$ lies in $P$. In normalized coordinates, $x'=h$ is the first suffix vertex, $z'=0$ is unscanned, and $y'=s+d-1$ lies in $Q$. The exchange leaves the first-hit count and degree at $x$ unchanged. The degree at $z$ decreases, and $y\in S_j$ supplies the needed spare degree.

For color $v$, use $s_v=(N+vd)/2$. Its deleted position $(k+1)d/2$ lies in $P$. The new endpoints have coordinates $s_v+h$ and $s_v$, both in $Q$, since $N-s_v=(k+1)d/2\ge d$. Both originally belong to $S_v$. Thus $xz$ is the unique all-negative pair in color $v$, and all degree and scan constraints hold.

For example, $q=5,d=3$ gives $N=15$, $j=1$, $v=3$, $x=10$, $y=5$, and $z=9$. After deleting $0$, move $\{10,5\}$ from color $0$ to color $1$, and $\{10,9\}$ from color $1$ to color $3$. This attains seven full reads and two survivor reads. Here $B(7,3)=19$ and $\binom{14}{2}=91$: the five cells use all $90$ first-hit places and one inferred pair. For $q=16,d=64$, the first case needs only the transfer of $\{672,352\}$ from color $0$ to color $5$.

\section{Removing two coordinates at even degree}
\label{app:remove-two}
Two removals create more than one possible obstruction in the cyclic scan. The argument below resolves them by explicit recolorings in the stated even-degree range. The restrictions on $q$ and $d$ are part of the construction; no extension to unlisted parity cases is asserted.

Assume $q\ge6$, $d=2h$, $N=qd=2m$, and $n=N-2$. We construct a partition with
\[
 T=(q+1)h-3.
\]
The conservation identity requires at least three all-negative pairs. The construction uses exactly three and fills every first-hit place.

Delete residues $0$ and $-1$ from the cyclic assignment modulo $N$. In color $c$, subtract $s=ch$, except in color $q-1$, where $s=-h$. Every normalized sum interval is $[0,d-1]$. The independent arcs are
\[
 P=[h,m-1],\qquad Q=[m+h,N-1],
\]
each of size $p=m-h$. Begin with $Q$ in every color except $q-1$, which begins with $P$, and use the corresponding cyclic suffix order.

For $1\le c\le q-2$, both deleted vertices lie in the $Q$ prefix. Removing them leaves $p-2$ prefix rows of size $d$, followed by the suffix counts $d-1,\ldots,1$. There are $T=p+d-3$ rows. In color $0$, deletion removes one $Q$ vertex and the leading suffix vertex $0\in L$. The latter has no neighbor in $Q$. The result has $p-1$ prefix rows of size $d$ and suffix counts $d-2,\ldots,1$; the last prefix row must lose one edge.

In color $q-1$, the deleted local vertices are $h\in P$ and $h-1\in L$. The only $P$ neighbor of $h-1$ was $h$. There remain $p-1$ prefix rows of size $d$, followed by an $H$ row at $m$ of size $d-1$; the $L$ row of size $d-2$ has disappeared. Remove one edge from the last prefix row and one from the row at $m$. The suffix then has counts $d-2,d-3,\ldots,1$. When $d=2$, both affected source cells have no positive suffix rows after these transfers.

\subsection{Three transfers}

In original coordinates, set
\[
 j=\left\lfloor\frac{2q+1}{3}\right\rfloor,\qquad
 t=2q-3j,\qquad
 k=\left\lfloor\frac{q-1}{2}\right\rfloor,
\]
\[
 e=\mathbf1_{\{t=1\}},\qquad f=\max(0,th+1).
\]
Then $t\in\{-1,0,1\}$ and $2\le k\le j-2\le q-4$. Make these transfers:
\[
\begin{array}{ccll}
\text{source}&\text{receiver}&\text{pair}&\text{row reduced}\\
0&j&\{(j+1)h-1,\ jd+e\}&jd+e\\
q-1&j-1&\{jh-1,\ (j-1)d+f\}&jh-1\\
q-1&k&\{m-h,\ m-h+1\}&m-h.
\end{array}
\]
Place the indicated vertices in the first two rows last in their respective prefixes. The inequalities $2j\ge q+1$ and $j\le q-2$ give
\[
 (j+1)h-1<m,\qquad m+h\le jd+e\le N-2,
\]
\[
 1\le jh-1<m-h\le(j-1)d+f\le N-2.
\]
The surviving $P$ prefix of the last color is $[1,m-h-1]$ in original coordinates. The third pair has local coordinates $m,m+1$ and reduces the leading $H$ row. Subtracting $N$ from the three original sums gives
\[
 (1-t)h-1+e,\qquad -(t+2)h-1+f,\qquad -d+1.
\]
These lie respectively in $[0,d-1]$, $[-d,-1]$, and $[-d,-1]$, confirming the source colors.

\subsection{Receiving cells}

In receiving color $c$, every surviving vertex in $[cd,cd+d]$ has a spare degree from deletion of $0$ or $-1$. For $c=j,j-1$, the second endpoint is in this interval, because $0\le e,f\le d$. The first endpoint has local coordinate $h-1$ and a dropped self-partner. For $c=k$, both endpoints lie in $[kd,kd+d]$, since $m-h-kd\in\{0,h\}$.

In color $k$, the new endpoints have local coordinates $(q-1-k)h$ and $(q-1-k)h+1$, both in the unscanned arc $P$. In colors $j$ and $j-1$, the second endpoint has local coordinate $jh+e$ or $(j-1)h+f$, strictly between $h$ and $m$. The first endpoint is the final suffix vertex $h-1$, whose unique remaining original neighbor is $h$. Replace the final probe $h-1$ by $h$. This still detects the old pair $\{h-1,h\}$, leaves the transferred pair unscanned, and changes no earlier first-hit count. The three receiving colors are distinct. Consequently, exactly three residual pairs remain, one in each receiving cell.

\subsection{The instance with 1,022 coordinates}

For $q=16,d=64$, retain residues $1,\ldots,1022$ and use modulus $1024$. The three recolorings are
\[
\begin{array}{ccll}
\text{pair}&\text{sum modulo }1024&\text{transfer}&\text{source adjustment}\\
\{383,704\}&63&0\to11&\text{end }Q\text{ at }704\\
\{351,640\}&991&15\to10&\text{end }P\text{ at }351\\
\{480,481\}&961&15\to7&\text{reduce the first }H\text{ count}.
\end{array}
\]
In color $11$, the shift is $352$, so the incoming pair has local coordinates $31,352$. Replacing the final probe at $31$ by a probe at $32$ distinguishes the old pair $\{31,32\}$ on a hit from the incoming pair on a miss.

Each cell has $478$ rows with $64$ partners, followed by one row of each size from $63$ to $1$. The scans have length $541$ and hit
\[
 16\left(478\cdot64+\frac{63\cdot64}{2}\right)=521728
\]
pairs. The three residual pairs bring the total to $\binom{1022}{2}=521731$. Every first-hit place is used; a vacancy would require another residual pair.

\section{Finite attainments at 1,021 through 1,018 vertices}\label{app:deeper}
The conservation identity locates the possible transition at $q=16$, $d=64$, but does not construct the tight partitions. For $r=3,4,5$, the verified finite witnesses modify the cyclic code on the surviving residues. Remove the first $r$ entries of $0,-1,1,-2,2$ modulo $1{,}024$. Use the independent $Q$ prefix shifted by $32c$ for $c<15$, and the $P$ prefix shifted by $992$ in class $15$.

The overfull rows lie in classes $0$ and $15$. A receiving class can infer a transferred edge if both endpoints remain untested and have spare degree. To free degree without changing first-hit counts, exchange the colors on $ux$ and $uz$ when $u$ is the earlier endpoint in both lists. Each affected rank loses and gains one edge. The degree changes at $x$ and $z$ have opposite signs, allowing a sequence of exchanges to cancel changes at intermediate vertices.

\begin{center}
\begin{tabular}{rrrrr}
\toprule
Vertices&Full budget&Recolored pairs&Inferred pairs&Unused hit positions\\
\midrule
1,021&540&8&6&0\\
1,020&539&64&10&0\\
1,019&538&104&15&0\\
\bottomrule
\end{tabular}
\end{center}
The recoloring counts describe particular witnesses and are not minimum-edit claims. The prior source record places their final colors, scans and direct verifier in the second study's \texttt{proofs/deeper/deeper.py}. These auxiliary files are outside the standalone reviewer kit; the evidence status is recorded in Appendix~\ref{app:evidence}.

In the $1{,}019$-vertex witness, residue $1{,}021$ appears among the first $475$ ranks of classes $0$ through $14$. Its local coordinate $1021-32c$ lies in $[573,1021]\subset Q$. Delete this vertex and omit its test. No surviving pair is first hit later. Append one endpoint of the unique residual pair in each of these fifteen classes. That final test has only one possible partner, so every input now gives a positive answer within $538$ tests. Class $15$ has no residual pair; skip the deleted vertex at its old rank $481$ and, if desired, pad the list with any unused vertex. No recoloring is required.

Since $16B(537,64)=517{,}648<\binom{1018}{2}=517{,}653$, the resulting full budget is optimal. More generally, appending one endpoint of the residual edge costs at most one extra test when a positive answer is required. Equation~\eqref{eq:triangular} makes that surcharge necessary for $1{,}019$ through $1{,}023$ vertices. It is zero at $1{,}018$, $1{,}024$ and $1{,}025$.

\section{Validating a deletion claim}\label{app:validation}
The extra test used to check a claimant is plainly sufficient. Proving it necessary is more delicate because a redesigned encoder might try to combine validation with survivor search. The saturated-vertex lemma limits that possibility by showing that the vertices benefiting from such a saving must form a clique.

Here a decoder receives a claimed endpoint $a$, probes the original pair, and must return the other endpoint when $a$ is present or reject the claim otherwise. Let $R$ be its worst-case budget. The claim itself is free, and the model assumes access before the edit.

\begin{lemma}[Saturated vertices]\label{lem:saturation}
If a class admits validation and recovery in $R$ tests, its maximum degree is at most $R+1$, and its degree-$R+1$ vertices form a clique. If its full cost is at most $T$, it contains at most $B(T,R)+1$ edges.
\end{lemma}
\begin{proof}
Even a true claim at a degree-$k$ vertex requires $k-1$ tests, giving the degree bound. Suppose $\deg(a)=R+1$. An adversary answers positively if $a$ is queried and negatively elsewhere while preserving all untested valid partners. To distinguish the $R+1$ true cases in $R$ tests, every query must eliminate a different partner. The path therefore never queries $a$ and consists of $R$ negative answers at neighbors of $a$.

Let $S$ be those tested neighbors. Every edge avoiding $a$ must meet $S$, or it would have the same transcript as the final valid case. A nonneighbor of $a$ can consequently have neighbors only in $S$, so its degree is at most $R$. Hence saturated vertices are pairwise adjacent.

In a full negative-path scan, only the first saturated vertex can first hit $R+1$ edges. Every later saturated vertex has an earlier saturated neighbor and loses that candidate. Thus only one first-hit rank can exceed the cap-$R$ allowance, and by at most one. The residual edge is already included in $B(T,R)$.
\end{proof}

\begin{theorem}[Validation costs one further test]\label{thm:validation}
For $n=1{,}024$, $q=16$, and every feasible full budget $T$, the minimum validation-and-survivor cost is $D^*(T)+1$.
\end{theorem}
\begin{proof}
Test the claimed endpoint first. If it is present, run the certified-deletion decoder, answering any subsequent query of that deleted coordinate negatively. This proves the upper bound.

For $256\le T\le543$, exact integer evaluation of~\eqref{eq:frontier} gives
\[
 \min_T\{32{,}736-B(T,D^*(T))\}=3,
\]
with the minimum at $T=279$. Lemma~\ref{lem:saturation} supplies at most one extra edge per class, so $R=D^*(T)$ is impossible even with a redesigned encoder.

For larger $T$, suppose $R=63$. Degrees are at most $64$, and each vertex must have degree $64$ in at least fifteen classes because its total degree is $1{,}023$. In one class, however, the degree-$64$ vertices form a clique of at most $65$ vertices. This would require $15\cdot1{,}024\le16\cdot65$, a contradiction.
\end{proof}

A sharper local criterion explains the saturation condition. For $R\ge1$, at a degree-$R+1$ vertex the first $R-1$ negative answers must already exclude every invalid edge; both leaves of the last test are needed for the remaining two true cases. Conversely, if $R-1$ neighbors hit every invalid edge, test them first. On a hit, test the claimant. After all misses, use one test to distinguish the final two partners. At an unsaturated vertex, testing the claimant first is sufficient.

\section{Canonical replacement and zero-read maintenance}\label{app:updates}
The updater need only determine the next message, so it may leave the surviving coordinate ambiguous. We first derive the exact local cost from the partition of candidates by next message. We then characterize the much stronger requirement that every certified replacement be processed without any read.

Let $X=\{a,y\}$, and let a certified replacement remove $a$ and insert a fresh $b\notin X$. The updater receives $a,b$ and $c=f(X)$, may probe the original support, and must return $f(\{b,y\})$. Only the new message is retained for the next operation. The model excludes the cost of writing the edit, certifying freshness or retaining an audit history.

\begin{proposition}[Local update cost]\label{prop:update}
For nonempty $S=N_c(a)\setminus\{b\}$, the exact update cost is the quantity in~\eqref{eq:update}.
\end{proposition}
\begin{proof}
Partition $S$ by the required next message. Query every vertex outside a largest part. A hit determines the new message; all misses leave that part. Conversely, as long as more candidates remain than fit in any one part, an adversary can answer negatively and preserve two different outputs. Queries of already known coordinates add no information.
\end{proof}

The following values were computed for selected original frontier encoders, not for every encoder attaining the same recovery costs. The middle columns exhibit a maximizing context.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
Full budget&Survivor budget&Candidates&Largest next-message class&Worst update\\
\midrule
256&238&239&34&205\\
274&175&176&20&156\\
398&92&93&7&86\\
536&64&65&5&60\\
543&63&64&32&32\\
574&63&62&62&0\\
\bottomrule
\end{tabular}
\end{center}
The last row uses a different encoder designed for zero-read maintenance. In the stored $543$-test half-block encoder, deleting vertex $0$ in message $1$ and inserting $32$ leaves $64$ possible survivors divided into two classes of size $32$. Formula~\eqref{eq:update} gives $32$ tests without requiring full survivor identification. This update value must not be transferred to the cyclic endpoint merely because both have recovery costs $(543,63)$.

The reproduced census evaluated the formula over $2{,}078{,}343{,}168$ feasible contexts across the $124$ original frontier encoders. For $k$ candidates, the bound $k-\lceil k/16\rceil$ permits pruning contexts that cannot exceed an incumbent maximum; partial class counts permit additional pruning. Stored maximizers were separately recalculated from the pair matrices. The census and its replay instructions are included in the companion source archive.

Repeated certified replacements preserve the invariant that the current message equals the fixed encoder's value on the current pair. Induction therefore gives a per-edit worst-case guarantee for arbitrary edit sequences. Allowing extra retained state or several valid messages per pair defines a different optimization problem.

\begin{theorem}[Zero-read structure and optima]\label{thm:zero-update}
Let $q\ge2$ be even, $d\ge2$ and $n=qd$. Under survivor cap $d-1$ and zero-read canonical replacement, the minimum adaptive full budget is
\[
 (q/2+1)d-2.
\]
With fixed full lists, the minimum is $n-q/2-1$.
\end{theorem}
\begin{proof}
Write $xy$ for the color of $\{x,y\}$. Declare $x\sim y$ when $xb=yb$ for every $b$ distinct from both, including equality as a special case. This is an equivalence relation. For transitivity at three distinct vertices, the assumptions $x\sim y$ and $y\sim z$, together with symmetry, make their three mutual colors equal. This handles the exceptional coordinate $y$; every other coordinate follows directly.

If $ax=ay$, a zero-read updater sees the same old message and replacement $(a,b)$ for either survivor whenever $b\notin\{a,x,y\}$. Hence $bx=by$. The comparison at $a$ is the hypothesis, so $x\sim y$. Conversely, equivalent vertices have the same color to every third vertex.

A single equivalence class would give a monochromatic clique of degree $n-1>d$. Each class therefore has an outside witness and size at most $d$. Since $n-1>q$, some class is nonsingleton. A vertex in that class sees every class, including its own, in distinct colors; otherwise two vertices from different classes would be equivalent. There are at most $q$ classes. Since their sizes are at most $d$ and sum to $qd$, there are exactly $q$ classes, all of size $d$.

The colors within and between classes form a symmetric Latin square. For a class of size two, its sole edge supplies the diagonal entry. Each color occupies $q$ positions. Off-diagonal positions occur in pairs, so every diagonal multiplicity is even. There are $q$ diagonal entries, and some color must be absent from the diagonal. Its graph consists of $m=q/2$ disjoint copies of $K_{d,d}$.

To search this graph, an adversary answers negatively until only one component remains feasible. Eliminating the other $m-1$ components costs at least $(m-1)d$ tests. If the remaining component has already lost $x$ tested vertices on one side and $y$ on the other, independent singleton search on its sides requires at least $(d-x-1)+(d-y-1)$ further tests. Including the previous $x+y$ tests gives the lower bound $(m+1)d-2$.

For a fixed list, omitting two vertices on either side of one component leaves indistinguishable edges. Omitting one on each side produces an all-negative edge and is possible in at most one component. Thus at most $m+1$ vertices can be omitted, giving the fixed-list lower bound.

For attainment, label the $q$ classes modulo $q$ and color an edge by the sum of its endpoint classes. Replacing $a$ by $b$ adds the difference of their class labels to the message. An odd color gives $m$ bipartite components. Search one full side of the first $m-1$ components until a hit, then find its partner. If they all miss, test $d-1$ vertices on each side of the last component. An even color gives $m-1$ bipartite components and two cliques; after the bipartite prefixes, $d-1$ tests in each clique suffice.

For fixed lists in odd colors, omit one vertex per bipartite component and one extra on the other side of the last component. In even colors, omit one vertex per component, including both cliques. These lists meet the projection conditions in Appendix~\ref{app:fixed} and attain the bound.
\end{proof}

\subsection{The original half-block endpoint}
For completeness, the $543$-test encoder used in the original update census can be specified without the stored table. Divide the $1{,}024$ vertices into sixteen groups of $64$, indexed by $\Z/15\Z\cup\{\infty\}$, and split each group into halves $0,1$ of size $32$. Use the same labels for messages. Give within-group edges the group's own color. For distinct finite groups $a,b$, use their midpoint $(a+b)/2$ modulo $15$, except that edges with $a-b=\pm2$ and opposite half labels receive color $\infty$. An edge between finite group $a$ and group $\infty$ has color $a+1$ when half labels agree and $a-1$ otherwise.

In a finite color $c$, the six ordinary midpoint group pairs other than $c-1,c+1$ give complete bipartite components. Test one side of each. Also test half $0$ of $c-1$, half $1$ of $c+1$, and half $1$ of $\infty$. These tests cover the remaining special edges. In color $\infty$, test half $0$ of every finite group. Each prefix has $480$ vertices and hits every edge outside a residual clique on the color's own group. A prefix hit needs at most $63$ additional tests; after misses, testing $63$ vertices of the clique recovers the pair. Degrees are at most $64$.

This is a different partition from the cyclic endpoint. In both, each vertex is deficient in exactly one class, but matching recovery costs and degree matrices does not imply matching update costs.

\section{Uniform mean survivor cost}\label{app:mean}
Worst-case cost depends on the largest neighborhood, while a uniform mean depends on the entire degree profile. This appendix first writes the mean exactly as a sum of neighborhood costs, then derives lower bounds from the total degree and scan constraints. The endpoint meets the lower bound; the intermediate empirical comparisons do not establish a complete mean-cost frontier.

Choose uniformly among the $2M$ oriented deletions. This measure is a modeling assumption, not a fitted workload. For a neighborhood of size $x\ge1$, the optimal total number of tests over its possible survivors is
\[
 F(x)=1+\cdots+(x-1)+(x-1)=\frac{(x-1)(x+2)}2,\qquad F(0)=0.
\]
A singleton test can isolate only one remaining candidate. Testing possible survivors and inferring the last therefore minimizes the total. Write $\overline D$ for the mean, and put $E_r=\sum_{c,v}(x_{cv}-r)_+$.

\begin{proposition}[Mean-cost lower bound]\label{prop:mean}
For $n\ge3$ and any feasible full budget,
\[
 2M\overline D\ge2H_1+\sum_{r=2}^{n-2}H_r,
\]
where
\[
 H_r=\max\{0,\ 2M-qnr,\ M-qB(T,r)\}.
\]
\end{proposition}
\begin{proof}
The degree sum gives $E_r\ge2M-qnr$. At a first-hit rank $i$ occupied by $v$, the charged edge count is at most
\[
 \min(r,T+1-i)+(x_{cv}-r)_+.
\]
Distinct scan vertices charge each excess at most once per class. Allowing one residual pair per class yields $M\le qB(T,r)+E_r$. Finally,
\[
 F(x)=2(x-1)_++\sum_{r=2}^{n-2}(x-r)_+
\]
for $0\le x\le n-1$. Sum over all class-vertex pairs and apply the bounds.
\end{proof}

\begin{center}
\begin{tabular}{rrrrr}
\toprule
Full budget&Mean lower bound&Original&Additive&XOR\\
\midrule
256&53.31760&56.44776&53.59866&53.57899\\
274&48.14327&49.89776&48.28650&48.29756\\
398&35.45126&35.69674&35.45640&35.45630\\
536&32.46040&32.46541&32.46166&32.46167\\
543&32.45357&32.45357&32.45357&32.45357\\
\bottomrule
\end{tabular}
\end{center}
The increments of $F$ are strictly increasing. The minimum under the total degree constraint requires degrees $63$ and $64$. At $T=543$, degree cap $64$ and per-vertex total $1{,}023$ force one degree $63$ and fifteen degrees $64$ per vertex. The total survivor cost is exactly $33{,}996{,}800$ over $1{,}047{,}552$ oriented inputs. Reaching that mean earlier would force the same cap and contradict Theorem~\ref{thm:frontier}.

At $T=256$, the historical schedule used $72{,}181{,}593$ survivor tests. The original, additive and XOR series used $59{,}131{,}959$, $56{,}147{,}388$ and $56{,}126{,}777$, respectively, while all had worst-case cost $238$. At every one of the $123$ starts below $543$, both later series improve on the original mean. This comparison concerns these realized partitions. It neither proves the intermediate means optimal nor establishes a general advantage for one translation group.

\section{Small degree caps and residual structure}\label{app:small-degree}
At degree at most two, every nontrivial component is a path or cycle. That structural restriction permits exact search-cost formulas and makes classical graph decomposition results applicable. The component calculation and the complete-graph partition construction are separate steps, both of which are needed for an encoder optimum.

\begin{theorem}[Degree at most two]\label{thm:degree-two}
Let $G$ have maximum degree at most two, $m$ edges, and $a$ components with an odd number of edges. Its full cost is zero for $m\le1$. For $m\ge2$, it is
\[
 \max\left\{\left\lceil\frac m2\right\rceil,\frac{m+a}{2}-1\right\}.
\]
\end{theorem}
\begin{proof}
Let $\tau(G)$ be the minimum vertex-cover size. A negative-path scan covers every edge except possibly one; adding one endpoint of the exception gives $\cost(G)\ge\tau(G)-1$~\cite[Proposition 4.1]{gerzen2008}. A path or cycle with $\ell$ edges has cover number $\lceil\ell/2\rceil$, so $\tau(G)=(m+a)/2$. Also $B(T,2)=2T$ for $T\ge1$, giving the other lower bound.

Choose alternating degree-two vertices in each component, beginning with the first internal vertex of a path. On an odd cycle, omit the last selection if needed to keep the chosen vertices independent. There are $b=(m-a)/2$ centers with disjoint pairs of incident edges. Scan them first. The $2b$ covered edges leave one isolated edge per odd component. If $a>0$, distinguish those edges using one endpoint of each except the last. The cost is at most $\max(b+1,b+a-1)$, equal to the stated bound. If $a=0$, stop before the final center and distinguish its two edges by testing one neighbor, for cost $b$.
\end{proof}

The cover obstruction can matter even when degrees agree at every vertex. Four disjoint triangles and a twelve-cycle both have twelve degree-two vertices and twelve edges. The triangles require seven tests; the cycle requires six. A decoder cannot remove this difference by reordering probes, although an encoder designer can choose a different partition.

\subsection{Matching classes}
At $d=1$, every class is a matching. Feasibility requires $q\ge n-1$ for even $n$ and $q\ge n$ for odd $n$, exactly as in~\eqref{eq:bounds}. For even $n$, label all but one vertex modulo $n-1$, pair the extra vertex with $i$ in round $i$, and pair the others as $i\pm j$. For odd $n$, delete one dummy vertex from the next even construction. Add empty colors as needed.

If two matching sizes differ by at least two, their union has an alternating path favoring the larger matching. Exchanging colors along it decreases the sum of squared sizes. Repetition balances sizes within one edge. The exact full cost is then $\lceil M/q\rceil-1$, since one edge in each nonempty matching can be inferred.

\subsection{Global optimum at degree cap two}
For $d=2$, incidence requires $q\ge\lfloor n/2\rfloor$. If $q\ge M$, singleton cells give cost zero. Otherwise the lower bound is $\lceil M/(2q)\rceil$, and it is attainable.

In the remaining range $q<M$, if $q\ge\lceil n/2\rceil$, divide $M$ into $q$ positive lengths differing by at most one. Their largest is at most $n-1$. Bryant's path-packing theorem~\cite{bryant2010}, stated explicitly in~\cite[Theorem 1.1]{javadi2016}, gives edge-disjoint paths of these lengths in $K_n$. Their total exhausts its edges. A path of length $\ell$ costs at most $\lceil\ell/2\rceil$, so the resulting maximum is $\lceil M/(2q)\rceil$.

The remaining case is odd $n=2k+1$, $q=k$. Walecki's decomposition gives $k$ Hamilton cycles~\cite{alspach2008}. Each costs $k+1$, exactly the lower bound. The cited restatement of Bryant's theorem is evidence for the same theorem, not an independent second result.

\section{Fixed full-recovery lists}\label{app:fixed}
A fixed list discards the ability to choose later tests after a positive answer. Its validity is therefore a question about whether different edges leave different traces on the tested vertices. We derive that criterion first, use it to bound the omitted vertices, and then give constructions attaining the four stated joint optima.

Fix a query list after the message is known and before any answers are observed. Assume $T\le n$, and pad each list $Q_c$ to $T$ distinct vertices. Two candidate edges give the same observation precisely when their intersections with $Q_c$ agree. Therefore a list is valid if and only if at most one edge lies wholly outside it and every tested vertex has at most one neighbor outside it. Edges with two tested endpoints identify themselves; the other two conditions distinguish single-positive and all-negative outcomes.

\begin{proposition}[Omitted-vertex bound]\label{prop:omitted}
Put $r=n-T$ and $L=\max\{0,n-1-(q-1)d\}$. Every fixed-list encoder under degree cap $d$ satisfies
\[
 rL\le T+2,\qquad 2|E(G_c)|\le T\min(d,T)+T+2.
\]
\end{proposition}
\begin{proof}
Every vertex needs at least $L$ incident edges in each class, since the remaining $q-1$ classes carry at most $(q-1)d$. In one class, omitted vertices have degree sum at most $T+2$: at most $T$ crossing edges and one internal edge. Each tested vertex has at most $T-1$ tested neighbors and one omitted neighbor, and also obeys the degree cap. Adding the tested and omitted degree sums proves the second inequality.
\end{proof}

For the four-bit instance these bounds are sharp at the following caps. Adaptive values are included for comparison; each column optimizes its encoder separately.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
Survivor cap&$L$&Maximum omitted&Fixed-list optimum&Adaptive optimum\\
\midrule
63&63&16&1,008&543\\
64&48&20&1,004&536\\
65&33&30&994&529\\
66&18&54&970&522\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The construction with sixteen omitted vertices}
Partition the vertices into $64$ blocks of size $16$. Mark sixteen distinct blocks, one per message. Between any two blocks, split the complete bipartite graph into sixteen cyclic perfect matchings, one per message. Within each block, factor its clique into fifteen perfect matchings, using every color except the block's mark; in an unmarked block, omit an arbitrary color. Every vertex then has degree $63$ or $64$ in each class.

Class $c$ tests every vertex outside its marked block. There is no color-$c$ edge inside that omitted block, and every tested vertex has exactly one color-$c$ neighbor in it. The projection criterion therefore holds with $1{,}008$ tests. More generally, the construction works for even $q$ and $n=qd$ with $d\ge q+2$, using $d$ blocks of size $q$. The bound $r(d-1)\le n-r+2$ forces $r\le q$, proving optimality.

\subsection{The other three sharp omitted-set sizes}
For $(d,r)=(64,16),(65,20),(66,30),(67,54)$, take sixteen disjoint special blocks $A_i$ of size $r$. Let the core size be $c=1{,}024-16r=kr+e$. Color $i$ omits $A_i$. A vertex of $A_i$ should have degree $L=1{,}023-15d$ in its own color and $d$ in each other color.

Use cyclic shifts to factor the complete bipartite graph between equal blocks. For a clique of even size $b$, label one vertex $\infty$ and the others modulo $b-1$; the matching indexed by $p$ pairs $\infty$ with $p$ and $p+j$ with $p-j$. These matchings partition the clique.

Between every pair of special blocks, assign one matching per color. Regard their indices as four-bit vectors, and define
\[
 A(a,b,c,h)=(b,c,h+a,a)
\]
over $\F_2$. Both $A$ and $I+A$ are invertible by direct substitution. For each color $i$ and nonzero $x$, assign $(r-16)/2$ additional matchings of color $i$ between blocks $i+x$ and $i+Ax$. The difference of the block labels determines $x$ and their order determines $i$, so every unordered block pair receives $r-16$ further matchings. Neither endpoint block is $i$. Every special vertex now has fifteen own-color edges and $r-1$ edges of each other color.

For the first three parameter pairs, $(k,e)=(48,0),(35,4),(18,4)$. From $A_i$, give one matching of color $i$ to each of the first $L-15$ full core blocks. For the remaining matchings, cycle continuously through the other fifteen colors by adding offsets $1,\ldots,15$ to $i$ modulo sixteen. Continue this cycle with one color for all edges from each remaining core vertex to $A_i$, then one color per internal matching of $A_i$. The non-own totals agree because they sum to $15d$ and the preceding contribution was balanced.

At $(d,r)=(67,54)$, the omitted-side degree sum is $rL=54\cdot18=972=T+2$, so every class must use its one all-negative edge. Two full core blocks bring the own-color degree to seventeen. Match the first $52$ vertices of $A_i$ to the remaining $52$ core vertices in color $i$, and give the pair of the final two special vertices color $i$. This is the unique internal omitted edge. Allocate the remaining $51$ shifts on the $52$-vertex sides by the continuing cycle. For the final two vertices, use those same $51$ colors and the next color $b$. Give $b$ to the internal matching containing their mutual edge, except for that edge, and continue the cycle on the other internal matchings. The additional $b$ exactly replaces the lost internal $b$.

Translation of the color offsets gives every core vertex $r$ edges of each color from the special blocks. Color the $c-1$ core matchings round-robin; its total degrees are $63$ or $64$. Every tested vertex has at most one neighbor in its omitted block in that class. The degree and projection conditions hold for all four assignments.

\subsection{A lower bound without the survivor constraint}
Remove the degree cap. Let $S_v$ be the set of messages whose lists test vertex $v$, put $k_v=|S_v|$, and let $\ell_{vw}=|S_v\cap S_w|$, including diagonal pairs. If two distinct vertices have disjoint profiles, their edge must be crossing or omitted in its assigned class. Hence at most $2q(T+1)+n$ ordered pairs have zero intersection. Padding each list to size $T$ gives $\sum_{v,w}\ell_{vw}=qT^2$, so
\begin{equation}\label{eq:fixed-upper}
 \sum_{v,w}(\ell_{vw}-1)_+\le qT^2+2q(T+1)+n-n^2.
\end{equation}
Since $\ell_{vw}\le\sqrt{k_vk_w}$,
\[
 (\ell_{vw}-1)_+\ge\frac{\ell_{vw}(\ell_{vw}-1)}{\sqrt{k_vk_w}},
\]
with a zero denominator interpreted as a zero term. Expanding over ordered distinct messages and using Cauchy--Schwarz gives
\begin{align*}
 \sum_{i\ne j}\left(\sum_{v:\,i,j\in S_v}k_v^{-1/2}\right)^2
 &\ge\frac{\left(\sum_v\sqrt{k_v}(k_v-1)\right)^2}{q(q-1)}.
\end{align*}
At $T=280$, the profile sizes sum to $4{,}480$. The function $g(x)=\sqrt{x}(x-1)$ is convex on $[0,\infty)$; for $x>0$,
\[
 g''(x)=\frac{3}{4\sqrt x}+\frac{1}{4x^{3/2}}>0.
\]
Thus the integer minimum uses $640$ values equal to four and $384$ equal to five. Even replacing $\sqrt5$ by $11/5$ gives
\[
 \bigl(640\cdot6+384\cdot4\cdot11/5\bigr)^2>240\cdot215{,}840.
\]
After division by $240$, this exceeds the right side of~\eqref{eq:fixed-upper}. No $280$-test code exists, and padding excludes every smaller budget. The unrestricted fixed-list optimum is therefore at least $281$.

\subsection{A 314-test upper bound}
Start from the affine plane on nine points over $\F_3$. Add one point for each of its four directions, extend every affine line by its direction point, and add the line containing all four direction points. This projective plane has thirteen points and thirteen lines, with every pair on one line.

Place $79$ ordinary vertices at each of the six affine points with first coordinate zero or one, and $78$ at each of the other seven projective points. This gives $1{,}020$ ordinary vertices. Use one message per projective line for pairs of ordinary vertices; ties for pairs at the same point can be broken arbitrarily. The two vertical lines with $315$ vertices omit one vertex each; all other lines have at most $314$. On a shortened line, a single positive identifies the unique omitted partner when applicable.

Add four extra vertices. Reserve $90$ ordinary vertices at affine points with first coordinate two, and partition the other $930$ into three groups of $310$. Each of the three additional messages tests one group and all four extra vertices, handling its mixed pairs and, in the first message, pairs of extra vertices. For each reserved ordinary vertex, assign its four extra partners bijectively to its four incident lines. Those four lines test all their ordinary vertices. A single positive on such a line identifies the assigned extra partner.

Every pair is covered with at most $314$ fixed tests. The degree cap is at most $314$, so the same upper bound holds with survivor allowance $313$. The precise unrestricted optimum remains in $[281,314]$.

\section{Alternative cyclic and affine witnesses}\label{app:original-witnesses}
This appendix preserves the cyclic and affine witnesses used in the historical finite studies. They serve as explicit implementations and reproduce the stated costs. The alternative block and field-sum affine constructions in Section~\ref{sec:separation} are the ones matched to the general formal existence proof. The distinction prevents verification of one construction from being attributed to every implementation of another.

The constructions in this appendix were developed for the original finite and matched-degree studies. They independently realize the costs in Theorem~\ref{thm:separation}. They are retained because the finite certificates and historical computational checks use these particular label maps. The general Lean existence proof instead uses the block and field-sum constructions of Section~\ref{sec:separation}; it does not certify this appendix's particular maps or orders. In what follows $q\ge2$ is a power of two, $s=2q$, $n=s^2$ and $d=2s$.

\subsection{The cyclic-sum witness}
Identify $V$ with $\Z/n\Z$ and assign
\begin{equation}\label{eq:cyclic}
 A(\{x,y\})=\left\lfloor\frac{(x+y)\bmod n}{d}\right\rfloor.
\end{equation}
If a self-partner $y=x$ is temporarily allowed, each vertex has $d$ partners in every class. Removing that partner lowers exactly one degree. Each interval of $d$ residues begins at an even residue and contains $d/2$ even residues, each with two preimages under doubling. Consequently each class has exactly $d$ deficient vertices.

Put $m=n/2$ and $h=d/2$. In class $c$, subtract $ch$ from each label, so that adjacency is determined by sums in $[0,2h-1]$ modulo $n$. First test the independent interval $[h,m-1]$. Its $m-h$ vertices each first hit $d$ edges. Follow this prefix by
\[
 m,\ h-1,\ m+1,\ h-2,\ \ldots,\ m+h-2,\ 1,\ m+h-1.
\]
The successive first-hit counts are $d-1,d-2,\ldots,1$. To see this directly, the vertex $m+i$ has $h-1-i$ later neighbors in $[m,m+h-1]$ and $h-i$ in $[m+h,n-1]$. The vertex $h-1-i$ has $h-1-i$ later neighbors in each of the lower suffix interval and $[m+h,n-1]$. No edge joins the two scanned suffix intervals. Vertex $0$ has no neighbor in the final independent interval.

The list has length $m+h-1$ and misses no edge. Every available first-hit position is occupied. Reducing the full budget by one removes $d$ positions per class, whereas all-negative inference restores at most one. The first inequality in~\eqref{eq:bounds} therefore excludes a smaller budget for every encoder under this degree cap. Since $n-1>q(d-1)$, the incidence bound also excludes a smaller survivor cost. This proves the assertions about $A$.

\subsection{The original affine coloring}
Use the points of $\F_s^2$. Pair the $s$ nonvertical slopes, assigning one slope pair to each of the $q$ colors. An edge joining points with different first coordinates receives its slope-pair color. Each vertex then has $2(s-1)$ neighbors in every color. We use only the usual incidence properties of the affine plane; a convenient account is given in~\cite[Definition 22 and Proposition 23]{bal2022}.

Label field elements by $0,\ldots,s-1$, with zero labeled $0$. On the vertical line whose first-coordinate label is $i$, assign a pair with nonzero second-coordinate difference labeled $z$ the color
\begin{equation}\label{eq:vertical}
 i+\lceil z/2\rceil\pmod q.
\end{equation}
Characteristic two makes each nonzero difference a perfect matching, independent of the endpoint order. The difference labeled $s-1$ is alone in color $i\bmod q$; the other colors receive two differences. Thus each vertex has the required single deficiency. Each color is deficient on two vertical lines, comprising $2s=d$ vertices. For any fixed nonzero difference and color, exactly two vertical lines assign that color.

Both encoders partition their deficient vertices into $q$ sets of size $d$. Matching these sets color by color gives a single vertex permutation under which the entire degree matrices agree.

\subsection{The original affine search order}
Fix a color. Any $s+1$ points contain two on a common line of its first slope and two on a common line of its second slope. The resulting edges are distinct. After $n-s-1$ negative tests, at least two candidate edges therefore remain, so
\[
 T(B)\ge n-s.
\]
This lower bound applies to every adaptive decision tree for the fixed encoder.

For the reverse inequality, construct the negative-path order backwards. Put $T=n-s$. Start with $s$ unscanned vertices inducing at most one edge. At addition $k$, a new vertex with at most $k$ neighbors already present can occupy scan position $T+1-k$. Reversing the additions then satisfies Proposition~\ref{prop:scan}.

Choose a nonvertical slope absent from the color and write its parallel lines as $L_0,\ldots,L_{s-1}$. Every such line is independent. A point of $L_1$ has two slope neighbors in $L_0$ and possibly one vertical neighbor. The vertical difference between the lines is fixed, so exactly two points have that additional neighbor. Order $L_1$ as $w_1,\ldots,w_s$, with the $s-2\ge2$ points having only two neighbors first.

Let $u,v$ be the neighbors of $w_1$ in $L_0$. The initial residual set
\[
 (L_0\setminus\{u\})\cup\{w_1\}
\]
contains precisely the edge $vw_1$. Add $u$ first and $w_2$ second. These additions contribute one and two edges, respectively, exactly meeting their allowances. Add the remaining points of $L_1$ next; each contributes at most three edges and now has an allowance of at least three. These operations use exactly $s$ additions.

The first point added from $L_2$ must be chosen with no vertical edge of the current color to $L_0$. There are $s-2$ choices. It has four slope neighbors and at most one vertical neighbor in $L_1$, so its cost is at most five at addition $s+1$. The remaining points of $L_2$ have at most six earlier neighbors, within their allowances. This choice is necessary for the smallest case $s=4$.

For $j\ge3$, a point of $L_j$ has $2j$ slope neighbors on earlier lines, at most two vertical neighbors, and none on its own line. The first allowance on that line satisfies
\[
 (j-1)s+1\ge4j-3\ge2j+2.
\]
Any order within those later lines is valid. Reversing all $s(s-1)=T$ additions gives $T(B)\le n-s$, proving the exact affine cost. The mean-cost assertion follows from Proposition~\ref{prop:mean} and the balanced degrees.\hfill$\square$

\section{Reproducibility and evidence coverage}\label{app:evidence}
The computational results are supported by three series of explicit certificates, auxiliary construction and enumeration programs, and historical formal-verification records, a subsequent complete replay of the earlier formal sources, and a general-theorem proof supplement. We distinguish executable reproduction of finite claims from verification of general mathematical statements.

The finite-replay counts below describe the recorded v0.3.3 reconciliation and its preceding standalone checks. The term ``fresh replay'' distinguishes those executions from the original construction records; it does not mean that the large computations were repeated for v0.4.1. This closing revision checks the manuscript, retrieved source identities and saved verification records.

\subsection{Finite-frontier format and construction record}
Each frontier certificate stores sixteen lists of $T$ distinct vertices as little-endian unsigned $16$-bit integers, followed by one message byte for each pair $u<v$ in lexicographic order. Its length is
\[
 32T+523{,}776\ \text{bytes}.
\]
These bytes describe a public code selected before a hidden pair is encoded. The pair-specific retained message is one of sixteen values.

The original frontier record contains $124$ run-start witnesses: nineteen inherited cases and $105$ additional run-start files. The source reports that $75$ of its $123$ searches needed no incoming-degree repair and $48$ finished after repair, using seeds $700000+T$. Its final table uses the half-block construction. Fresh exhaustive decoding of that original series used $18{,}651{,}067{,}410$ tests.

The reviewer kit's new generator uses seeds $3100000+T$ at the $123$ starts below $543$. The additive series uses twenty-five exchanges across seven partitions, and the XOR series twenty-nine across eight. Both use the cyclic endpoint at $543$. A retry schedule is implemented, but neither recorded successful series uses it. Generation reads no original certificates, saved scans or target metric table. Expected digests and metrics are compared only after the generated series has been decoded.

\begin{center}\small
\begin{tabular}{lrrr}
\toprule
Series&Full tests&Survivor tests&Total tests\\
\midrule
Original (fresh replay)&13,206,055,862&5,445,011,548&18,651,067,410\\
Additive (fresh replay)&13,204,908,796&5,337,117,779&18,542,026,575\\
XOR (fresh replay)&13,204,894,115&5,337,286,831&18,542,180,946\\
\bottomrule
\end{tabular}
\end{center}
Each row represents $124$ certificates, $64{,}948{,}224$ full inputs and $129{,}896{,}448$ oriented deletions. Counts are summed over run starts without weighting by run length. The new rows share their final certificate, so together they have $247$ distinct certificate digests. Across all three series there are $372$ certificate entries and $371$ distinct certificate digests. Counting each series once gives $584{,}534{,}016$ full and survivor inputs and $55{,}735{,}274{,}931$ coordinate tests. The shared endpoint is counted twice in these totals. The corresponding input count over distinct certificates is $582{,}962{,}688$. These are exhaustive finite inputs, not independent statistical samples.

\subsection{Reproduction and consistency checks}
The original full source archive passed its root manifest (593 entries) and both nested study manifests (222 and 68 entries). The standalone kit's ten-entry manifest also passed. The reproduction environment was Linux, Python 3.13.5, NumPy 2.3.5 and GCC 14.2.0; the earlier standalone regeneration used the same compiler family and C++17. The original and later construction series were regenerated separately and matched their recorded certificate bytes. The fresh complete historical validation reproduced the original decoder traces, canonical replacement maxima, zero-read construction, and fixed-list and joint extensions. All $124$ original certificates and the historical witness passed relabeling checks and ten rejection tests each. The two later series additionally passed the full cross-check against both the earlier structural checker and the later decoder, including $253$ negative controls per series. Independent degree accounting recovered every recorded survivor total. A separate parser from the editorial review checked six boundary certificates and seven additional malformed inputs. These are internal implementation checks, not independent third-party replication.

The companion archive contains the generator, validators, input certificates, expected metrics and replay instructions. From a clean extraction, run \texttt{bash check.sh --full}. To regenerate both later series without the historical evidence, run \texttt{bash reproduction/run.sh standalone}. For the full comparison, run \texttt{bash reproduction/run.sh full} from the finite evidence directory. This regenerates both series and compares them with the historical data. The standalone kit alone does not support the latter mode. The archived inputs were left unchanged; all root manifest entries still matched after replay.

\begin{center}\small
\begin{tabular}{p{0.28\linewidth}p{0.62\linewidth}}
\toprule
Claim group&Fresh computational coverage\\
\midrule
Original frontier&All $124$ run starts regenerated byte for byte; exact traces and decoder maxima reproduced.\\
Later frontier series&Both sets of $124$ certificates reproduced; structural cross-checks, $506$ rejection controls and exact degree-based means matched.\\
Neighboring populations&Construction sweeps and finite boundary table matched; parity exclusions and two-removal cases reproduced.\\
Eight finite populations&$4{,}169{,}784$ full inputs and $8{,}339{,}568$ oriented deletions; all direct query trials reproduced.\\
Degree at most two&$4{,}299$ construction cases through $30$ vertices, unrestricted minimax on $17{,}958$ labeled graphs, and cover/minimax checks on $682$ path and cycle types matched.\\
Matched-degree family&Field and scan checks for $q=2,4,8,16$ and matching of the degree matrices reproduced. These checks concern the original witnesses, not the alternate formal construction.\\
Replacement census&All recorded maxima and maximizing contexts reproduced across $2{,}078{,}343{,}168$ feasible contexts, using the proved pruning bounds.\\
Small parameter census&The $455$ feasible triples and all $97$ positive-budget witnesses verified, including the four originally unresolved searches.\\
\bottomrule
\end{tabular}
\end{center}

The affine check at $s=4$ is particularly relevant to the corrected proof. The reproduced calculation fixes the field labels and varies the color, absent slope and order of the four lines. In $32$ of the $2\cdot2\cdot24=96$ configurations, an arbitrary first point of $L_2$ exceeds its allowance of five. Both choices prescribed by the corrected argument work in every configuration, giving $192$ valid orders. This negative result is retained because it explains the selection rule in Appendix~\ref{app:original-witnesses}.

At $n=16$, the reproduced minimax calculation also optimizes over unrestricted adaptive trees. For a live edge set $S$, define $C(S)=0$ when $|S|\le1$ and otherwise minimize
\[
 1+\max\{C(S_v),C(S\setminus S_v)\}
\]
over vertices that split $S$ into two nonempty parts, where $S_v$ is the set of edges incident to $v$. The computed costs are eleven for each cyclic cell and twelve for each affine cell, with $65{,}457$ and $65{,}473$ candidate sets visited per cell, respectively. This finite optimization supports the smallest family member and does not prove the infinite theorem.

The small-grid census uses $3\le n\le16$, $2\le q\le\min(6,M)$ and $1\le d<n$, retaining the $455$ triples satisfying incidence. It tests the first budget allowed by capacity. Reusing a witness at the least degree cap for a common $(n,q,T)$ and handling $T=0$ by singleton classes leaves $97$ targets. The first search gave $93$ witnesses and four timeouts. Direct constructions resolved three; the final case $(n,q,d,T)=(16,3,6,9)$ was resolved by imposing all $39$ first-hit positions and one residual edge in every class. The initial timeouts are inconclusive searches, not counterexamples. The verified witness census supports only this finite grid.

\subsection{The earlier receipt review and the certificate bridge}
The formal source record pins Lean 4.34.1 (commit \texttt{5045d0056413}) and Mathlib at revision \texttt{d13f23b723b8}. The historical transcripts record stock-kernel compilation and module replay with trusted imports. In the v0.3.3 editorial reconciliation, all nineteen recorded upstream Git blob hashes, fifteen adjacent-study prerequisite hashes, and the axiom-report inventory were reconciled with the supplied sources. The receipt-only validation script passed, including its three historical rejection diagnostics. The following groups account for the 32 explicitly audited MEM07 and certificate-bridge declarations:
\begin{center}\small
\begin{tabular}{p{0.24\linewidth}rp{0.52\linewidth}}
\toprule
Group&Roots&Scope of historical records\\
\midrule
Scan&6&Scan characterization, recovery and first-hit fibers.\\
Authentication&5&Saturation, capacity and necessary bound.\\
Price and endpoint&5&Conditional exactness and unconditional $543$-test endpoint.\\
Controls&1&Small finite scan control.\\
Census bridge&2&Certificate soundness and reverse endpoint.\\
Adjacent&4&Parity, threshold and decoder lower bound.\\
Excess&5&Triangular excess and actual final-fiber necessity.\\
Frontier&4&Arithmetic obstruction including the $537$-test exclusion.\\
\bottomrule
\end{tabular}
\end{center}
Each of these 32 roots has a recorded axiom report containing only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The nineteen inherited modules also supply 64 historical axiom-report entries using subsets of those axioms. The source and receipt crosswalk, including the named statements, is in the reconciliation supplement. These are historical records; they are not fresh axiom audits.

The certificate bridge proves the conditional statement
\[
 \texttt{Census.check}\ b\ T\ D=\texttt{true}
 \quad\Longrightarrow\quad
 \texttt{Joint.Achieves}\ 1024\ 16\ T\ D.
\]
The historical compiled Lean program evaluated the $124$ original certificate files and the earlier witness. The kernel did not reduce $124$ embedded arrays. The C++ and Python replays in that reconciliation check the bytes within the same research lineage; they did not re-execute that Lean program. In particular, the entire finite frontier is not asserted as an unconditional kernel theorem. The earlier positive construction families retain their written proofs and finite checks. The v0.3.3 reconciliation did not perform a fresh pinned build or independent kernel replay of those earlier records.

\subsection{Subsequent complete replay of the earlier formal sources}
After the receipt-only reconciliation, a separate proof archive was committed at
\begin{center}\small\texttt{e58e32a6505ecf4582ae7e5a867e85de91e4c9ce}.\end{center}
Its recorded clean build and stock replay cover all 31 project modules using the pinned prebuilt imports. The export requests 137 public theorem names: the 32 direct targets listed above, 64 previously audited inherited targets and 41 further public theorems. Nineteen private helpers are also represented with proofs in the dependency closure. The declaration ledger therefore has 156 named theorem records. Public and private signature logs report only subsets of \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. These counts describe formal coverage, not 156 distinct research contributions.

The decoded export has 42,428,984 bytes and SHA-256
\begin{center}\footnotesize\ttfamily 4e7ab0cf2a7ca3c0a5b07db6e85d5dcbbc5e0c3e4aba10ee37b3781f7b3fd5fd\end{center}
The three saved readback receipts bind their successful runs to these same bytes. Nanoda reports 8,780 checked declarations and prints all 137 public roots. Con-leche and Con-ron each accept 8,025 declarations in verified mode. All three accept the positive control; Nanoda rejects the forbidden-axiom control, and the other two decline it with nonzero exit status. The compiled certificate checker accepts the 124 original frontier files and the historical witness, and rejects seven corruptions. That execution does not include the two later certificate series and is not kernel reduction of embedded arrays.

The archive retains the unsuccessful attempts. The first Nanoda run encountered a printing error when output was suppressed; enabling output resolved it in the saved readback. The initial signature audit used an unavailable display option and succeeded after correction. Lean4Lean and the hardened checker from the installed 4.35.0 and 4.36.0 distributions could not read the 4.34.1 module headers. The latter probes concern the endpoint module and are not successful whole-project checks.

This later record strengthens the verification coverage of the earlier formal sources while leaving the earlier manuscript and its reconciliation history intact. It does not add a formal proof of the matched-degree family: that result belongs to the separate supplement described next. Nor does the conditional certificate soundness theorem make the entire finite frontier an unconditional kernel theorem.

\subsection{General-theorem verification record}\label{app:general-verification}
The new proof supplement is preserved at repository commit
\begin{center}\small\texttt{6fa56eec328c83e912e506242201986b3ba35db9}.\end{center}
Its source is pinned to Lean 4.34.1, commit \texttt{5045d0056413}, and Mathlib \texttt{d13f23b723b8}. The eight new modules are \texttt{Core}, \texttt{Layers}, \texttt{Affine}, \texttt{Blocks}, \texttt{Costs}, \texttt{Mean}, \texttt{Separation}, and \texttt{Sharp}. Their build and stock module replay receipts record zero exit status. The declaration ledger assigns 68 named proof roots to the same dependency-closed export; the audit transcript records 67 axiom-dependent roots (using only subsets of \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) and one axiom-free root, \texttt{Separation.sym\_col}.

\begin{center}\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.43\linewidth}>{\raggedright\arraybackslash}p{0.47\linewidth}}
\toprule
Manuscript claim & Principal Lean declaration(s), namespace \texttt{Separation}\\
\midrule
Proposition~\ref{prop:growth} & \texttt{full\_iff\_growth}\\
Theorem~\ref{thm:factor} & \texttt{capped\_lower}, \texttt{any\_upper}, \texttt{factor\_two}\\
Theorem~\ref{thm:separation} & \texttt{field\_pair}, \texttt{matched} (with \texttt{Result}, \texttt{Profile})\\
Exact block and affine budgets & \texttt{Blocks.fast}, \texttt{Plane.cost}\\
Uniform mean survivor optimum & \texttt{score\_exact}, \texttt{mean\_opt}\\
Four-bit matched-degree instance & \texttt{four\_bit}\\
Sharp leading constant & \texttt{asymptotic}\\
Corollary~\ref{cor:additive} & Written consequence; not a separately exported root\\
\bottomrule
\end{tabular}
\end{center}
For mean-cost statements, the Lean quantity \texttt{score} equals twice the total optimal survivor work summed over all ordered deletions. Dividing it by $2n(n-1)$ gives the manuscript's uniform mean, equivalently $\sum_{v,c}F(x_{cv})/[n(n-1)]$. This normalization is part of the statement correspondence; the factor two is an integer-arithmetic convention in the formalization.

The recorded decoded export has 158,483,992 bytes and SHA-256
\begin{center}\footnotesize\ttfamily 778e87b9171b2125babf69e2a2c76690533675521616edb56131dc5387b38474\end{center}
All 68 ledger rows identify this digest. The archived rebuilding procedure compares a fresh export byte for byte against the preserved stream; the proof supplement reports a match. The initial and decompressed-copy receipts both record successful exit for Nanoda, Con-leche and Con-ron, with the same input digest. Nanoda reports 26,875 checked declarations and prints the 68 roots. Con-leche and Con-ron report 25,557 declarations accepted in verified mode; both record hoisting two declarations before the pinned natural-number operations. Counts are checker-specific, not numbers of distinct new mathematical results. The receipt logs also record rejection of the forbidden-axiom control by all three kernels. The three checkers operated on a common combined export, not independent formalizations or separate runs for each root. Attempts with Lean4Lean and the hardened module checker on Lean 4.35.0 and 4.36.0 encountered incompatible 4.34.1 module headers and are not counted as passes.

The v0.4.0 integration inspected the source statements and receipts and matched the supplement PDF's Drive checksum to the Git manifest. The v0.4.1 closing review additionally reconciled both proof archives. It retrieved 38 source and receipt files at identified Git revisions, checked their Git object identities, verified that all 68 new source locations carry the recorded source digests, checked both declaration ledgers against their export identifiers, and confirmed the public roots in the saved Nanoda outputs. The included receipt-audit program also checks each saved proof, positive-control and forbidden-axiom receipt. These are fresh consistency checks of archived records. The closing review did not rerun a kernel, rebuild the pinned Lean environment, or rehash either complete decoded proof stream. The machine-checked claims are limited to the named statements in their respective archives. The formal existence theorem uses alternative block and affine witnesses rather than certifying every detail of the older cyclic and affine implementations. The full finite frontier still rests on its finite certificates and the separately verified soundness bridge. Corollary~\ref{cor:additive} is an analytical consequence introduced in v0.4.0; no new Lean verification is claimed for it. Independent human review and comprehensive priority assessment remain outstanding.

\subsection{Packaging and historical attribution}
The standalone kit's documented mode has a recorded pass. Its optional \texttt{full} mode requires scripts and evidence absent from that ZIP and belongs to the broader source tree. The original reviewer kit and its checksums are preserved. Use \texttt{bash run.sh standalone} in that kit.

The Zenodo deposit includes the PDF, TeX sources, vector figure, finite certificates, reviewer kit and both proof archives. The finite evidence ZIP contains the claim-to-evidence map, build instructions and updated manifests for the public subset, which omits superseded manuscripts. The receipt audit checks saved records only.

Triesch's original note and Gerzen's dissertation support the historical attribution; the full Aigner--Triesch journal article was not inspected. Bal--DeBiasio's numbering follows the published article. Bryant's path theorem was checked through the cited restatement, and Alspach's bibliographic metadata was corroborated without recovering the full article. The G\'al--Miltersen author version and the bootstrap paper supply the model definitions discussed in Section~2. Triesch's 1994 probabilistic paper remains a full-text gap; no mean-cost theorem or novelty conclusion is inferred from its title. These limits qualify the historical review. The mathematical and editorial reviews remain AI-assisted checks within this project's lineage, not independent human review.

\clearpage
\phantomsection

\end{document}